\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{graphicx}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{csquotes}
\usepackage[doi=false,isbn=false,url=false,eprint=false,maxbibnames=99,date=year,backend=bibtex]{biblatex}
\renewbibmacro{in:}{}
\AtEveryBibitem{\clearlist{language}}
\usepackage{needspace}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=black,filecolor=black,urlcolor=black,citecolor=black,
  pdftitle={Branching random walks on hyperbolic groups: limit measure and speed spectrum}}
\graphicspath{{./figures/}}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[thm]{Definition}
\newtheorem{remark}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand*{\eps}{\varepsilon}
\newcommand*{\RR}{\mathbb{R}}
\newcommand*{\NN}{\mathbb{N}}
\newcommand*{\EE}{\mathbb{E}}
\newcommand*{\PP}{\mathbb{P}}
\newcommand*{\QQ}{\mathbb{Q}}
\newcommand*{\FF}{\mathbb{F}}
\newcommand*{\HH}{\mathbb{H}}
\newcommand*{\cA}{\mathcal{A}}
\newcommand*{\cF}{\mathcal{F}}
\newcommand*{\cG}{\mathcal{G}}
\newcommand*{\cP}{\mathcal{P}}
\newcommand*{\cS}{\mathcal{S}}
\newcommand*{\cT}{\mathcal{T}}
\newcommand*{\cC}{\mathcal{C}}
\newcommand*{\cB}{\mathcal{B}}
\newcommand*{\bu}{\mathbf{u}}
\newcommand*{\bT}{\mathbf{T}}
\newcommand*{\dG}{\partial\Gamma}
\newcommand*{\bG}{\overline{\Gamma}}
\newcommand*{\Mi}{M_\infty}
\newcommand*{\dimH}{\dim_{\mathrm H}}
\newcommand*{\ldim}{\underline{d}}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diam}{diam}

\title{Branching random walks on hyperbolic groups: \\ limit measure and speed spectrum}
\author{David Geldbach\\ \small\texttt{david.geldbach@gmail.com}}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
Consider a supercritical branching random walk on a non-elementary hyperbolic group, with mean offspring number $\lambda>1$ and a finitely supported step law of drift $\ell$ and entropy $h$. The normalised empirical measures are known to converge to a random measure $\mu_\infty$ on the Gromov boundary. We prove that $\mu_\infty$ is exact dimensional, of dimension $\min(\log\lambda,h)/(\ell\log a)$ in a visual metric of parameter $a$, and that it is singular with respect to harmonic measure when $\lambda\le e^h$ and absolutely continuous when $\lambda>e^h$. For symmetric walks, the dimension of $\mu_\infty$ is strictly smaller than the dimension of the limit set when $\lambda<e^h$, and on groups that are not virtually free for every $\lambda$. Both dimensions are governed by one function of the speed of the rays of the genealogical tree, which bounds the dimension of the set of boundary points reached at each speed, with equality for symmetric walks in the transient regime. Together with an occupation estimate for the Green function at the spectral radius, this gives a new proof, without Ancona inequalities, of the formula of Sidoravicius--Wang--Xiang and Dussaule--Wang--Yang for the dimension of the limit set.
\end{abstract}


\medskip
\noindent\textbf{AI provenance statement.} This preprint was developed with the extensive help of AI systems. The text and the proofs of this first version are written primarily by AI, the conceptualisation of the results and choice of mathematical models is the author's. The results have been partially conjectured in the author's previous work \cite{geldbach_hyperbolic_2025}. The proofs use methods known to the author, are related to the author's previous work and ideas, but have not yet been fully checked. The AI models used were Claude Fable 5.2, Opus 5.5, and ChatGPT Astra 6.2. A more polished and checked version will be published to arXiv in the future.

\section{Introduction}\label{sec:intro}

A transient random walk on a non-elementary hyperbolic group converges to a point of the Gromov boundary. The law of this point is the harmonic measure $\pi$. When the walkers branch, two random objects appear on the boundary. The \emph{limit set} $\Lambda$ is the set of accumulation points of all particles; it sees every particle, including exceptional ones. The \emph{limit measure} $\mu_\infty$ is the limit of the normalised empirical measures; it sees only the bulk of the population. This paper determines the dimension and the measure class of $\mu_\infty$ (Theorem~\ref{thm:measure}). It then explains the relation between $\mu_\infty$ and $\Lambda$ through the escape speeds of the rays of the genealogical tree (Theorems~\ref{thm:spectrum} and \ref{thm:gap}).

The existence of $\mu_\infty$ is due to Kaimanovich and Woess \cite{kaimanovich_limit_2023} and to Candellero and Hutchcroft \cite{candellero_boundary_2023}. Brieussel, Kaiser, Kl\"otzer and Sava-Huss \cite{brieussel_phase_2026} computed the entropy of the empirical measures and asked about the measure class of $\mu_\infty$. The dimension of $\Lambda$ was computed for symmetric walks by Sidoravicius, Wang and Xiang \cite{sidoravicius_limit_2023} and by Dussaule, Wang and Yang \cite{dussaule_branching_2025}. On free groups, Lai, Ma and Wang \cite{lai_multifractal_2024} decomposed $\Lambda$ according to the speed of the rays. For branching Brownian motion in the hyperbolic plane, $\Lambda$ was analysed by Lalley and Sellke \cite{lalley_hyperbolic_1997} and $\mu_\infty$ in \cite{geldbach_hyperbolic_2025}.

\subsection{The model}\label{sec:model}

\emph{Standing assumptions.} Throughout, $\Gamma$ is a non-elementary hyperbolic group with a fixed finite symmetric generating set $\cS$. The step law $\mu$ is a finitely supported probability measure on $\Gamma$ whose support generates $\Gamma$ as a semigroup; we say that $\mu$ is \emph{admissible}. It is not necessarily symmetric; we call $\mu$ \emph{symmetric} if $\mu(x)=\mu(x^{-1})$ for all $x$. The offspring law $(p_k)_{k\ge1}$ has $p_0=0$ (no deaths), mean $\lambda=\sum_kkp_k>1$ and $\sum_kk^2p_k<\infty$. The statements below repeat only the hypotheses that go beyond these.

\emph{Geometry.} We write $|x|$ for the word length, $(x|y)$ for the Gromov product based at the identity $e$, $\dG$ for the Gromov boundary, and $v=\lim_n\frac1n\log\#\{x:|x|=n\}$ for the volume growth rate. A \emph{visual metric of parameter $a>1$} is a metric $d_a$ on $\dG$ with $C_a^{-1}a^{-(\xi|\eta)}\le d_a(\xi,\eta)\le C_aa^{-(\xi|\eta)}$; such metrics exist for all $a>1$ close enough to $1$ \cite{ghys_sur_1990}. All dimensions refer to such a metric. Changing $a$ multiplies every dimension by the ratio of the logarithms; for example, $\dimH\dG=v/\log a$ \cite{coornaert_mesures_1993}.

\emph{The random walk.} The $\mu$-random walk from $e$ is $S_n=X_1\cdots X_n$, with i.i.d.\ increments $X_i$ of law $\mu$; we write $P^n(x,y)=\PP(S_n=x^{-1}y)$. It has a \emph{drift} $\ell=\lim_n|S_n|/n>0$ and an \emph{entropy} $h=\lim_n-\frac1n\sum_xP^n(e,x)\log P^n(e,x)>0$. It converges almost surely to a point of $\dG$, whose law $\pi$ is the \emph{harmonic measure}. Its spectral radius is $\rho=\limsup_nP^n(e,e)^{1/n}$, and $R=1/\rho>1$. The \emph{rate function} $I$ of $|S_n|/n$ describes the large deviations $\PP(|S_n|\approx sn)=e^{-nI(s)+o(n)}$; it is convex, possibly infinite, and vanishes only at $\ell$ \cite{boulanger_large_2023}. The Green function is $G_z(e,x)=\sum_{n\ge0}z^nP^n(e,x)$. The \emph{Green growth rate} $\omega(z)$, $0<z<R$, is its exponential growth rate $\limsup_n\frac1n\log\sum_{|x|=n}G_z(e,x)$ on spheres, and $\omega(R)=\lim_{z\uparrow R}\omega(z)$. Precise definitions are in Sections~\ref{sec:prelim} and \ref{sec:proof3:omega}.

\emph{The branching random walk.} At time $0$ there is one particle at $e$. Each particle has an independent number of children with law $(p_k)$, and each child is displaced from its parent by an independent $\mu$-step. We write $Y_u$ for the position of the particle $u$, $|u|$ for its generation, and $Z_n$ for the number of particles in generation $n$. Almost surely the empirical measures
\[
\mu_n=\frac1{Z_n}\sum_{|u|=n}\delta_{Y_u}
\]
converge weakly to a random probability measure $\mu_\infty$ on $\dG$, the \emph{limit measure} \cite{kaimanovich_limit_2023,candellero_boundary_2023} (Lemma~\ref{lem:exist}). The \emph{limit set} $\Lambda\subseteq\dG$ is the set of accumulation points in $\dG$ of $\{Y_u\}$. The process is \emph{transient}, that is, every element of $\Gamma$ is visited by finitely many particles, for $\lambda\le R$, and \emph{recurrent} for $\lambda>R$ \cite{benjamini_markov_1994,gantert_critical_2006}. We call $\lambda=R$ the \emph{transience threshold}. A \emph{ray} is an infinite line of descent $\bu=(u_0,u_1,\dots)$ in the genealogical tree. It has \emph{speed} $s>0$ if $|Y_{u_k}|/k\to s$; then $Y_{u_k}$ converges to a point $\Phi(\bu)\in\dG$, the \emph{endpoint} of $\bu$ (Lemma~\ref{lem:geom}). For $s>0$ the \emph{speed set} is
\[
\Lambda_s=\{\Phi(\bu):\ \bu\text{ a ray of speed }s\}\subseteq\Lambda .
\]
A Borel probability measure $\nu$ on $\dG$ is \emph{exact dimensional} of dimension $D$ if, for $\nu$-a.e.\ $\xi$, $\log\nu(B(\xi,r))/\log r\to D$ as $r\to0$. Then the Hausdorff and packing dimensions of $\nu$ all equal $D$, and we write $\dim\nu=D$.

\emph{Running example.} Consider simple random walk on the free group $\FF_2$, with the metric $3^{-|\xi\wedge\eta|}$, where $\xi\wedge\eta$ is the longest common prefix (Section~\ref{sec:example:free}). Then $a=3$, so that $\dim\partial\FF_2=1$, and one has $\ell=\frac12$, $h=\frac12\log3=\ell v$, $R=2/\sqrt3\approx1.155$ and $e^h=\sqrt3\approx1.732$.

\subsection{Results}\label{sec:results}

\needspace{10\baselineskip}
\begin{thm}[The limit measure]\label{thm:measure}
Almost surely:
\begin{enumerate}[label=(\arabic*)]
\item $\mu_\infty$ is exact dimensional with $\displaystyle\dim\mu_\infty=\frac{\min(\log\lambda,\,h)}{\ell\log a}$;
\item $\mu_\infty$ is singular with respect to $\pi$ if $\lambda\le e^h$, the threshold $\lambda=e^h$ included;
\item $\mu_\infty$ is absolutely continuous with respect to $\pi$ if $\lambda>e^h$.
\end{enumerate}
\end{thm}

Since $\dim\pi=h/(\ell\log a)$ \cite[Thm.~1.1]{tanaka_dimension_2019}, part (1) says that $\mu_\infty$ has the dimension of a measure that charges about $\lambda^n$ points at distance $\ell n$, until this is capped by the dimension of $\pi$. No symmetry of $\mu$ is needed.

Parts (2) and (3) answer a question of Brieussel, Kaiser, Kl\"otzer and Sava-Huss for finitely supported walks on hyperbolic groups. They proved that the Shannon entropy of $\mu_n$, divided by $n$, tends to $\min(\log\lambda,h)$ on every countable group. They asked whether $\mu_\infty$ is singular with respect to harmonic measure for $\lambda\le e^h$ and absolutely continuous for $\lambda>e^h$ \cite{brieussel_phase_2026}. Candellero and Hutchcroft asked for the fine properties of the limit measure on hyperbolic groups, naming its Hausdorff dimension \cite[\S4, Problem~4.3 and the preceding paragraph]{candellero_boundary_2023}; part (1) computes this dimension. They also described as plausible a scenario in which the limit measure is always singular with respect to harmonic measure on non-amenable groups \cite[\S4]{candellero_boundary_2023}. Part (3) shows that this does not happen above $\lambda=e^h$. For symmetric $\mu$ this threshold satisfies $e^h\ge R^2>R$ (see the proof of Theorem~\ref{thm:gap}), so the measure class changes strictly inside the recurrent regime, not at the transience threshold $\lambda=R$.

To compare $\mu_\infty$ with $\Lambda$ we split the boundary according to the speed of the rays. For $s>0$ let
\[
f(s)=\frac{\log\lambda-I(s)}{s}\qquad(\text{so }f(s)=-\infty\text{ if }I(s)=\infty).
\]
In words, $f(s)$ is the exponential growth rate, per unit of distance, of the expected number $\lambda^n\PP(|S_n|\approx sn)$ of particles of generation $n$ at distance about $sn$.

\needspace{10\baselineskip}
\begin{thm}[The speed spectrum]\label{thm:spectrum}\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item Almost surely, simultaneously for all $s>0$: $\Lambda_s=\emptyset$ if $I(s)>\log\lambda$, and $\dimH\Lambda_s\le f(s)/\log a$ if $I(s)\le\log\lambda$.
\item If $\mu$ is symmetric and $1<\lambda\le R$, then for each fixed $s>0$ with $I(s)\le\log\lambda$, almost surely $\Lambda_s\neq\emptyset$ and $\dimH\Lambda_s=f(s)/\log a$.
\end{enumerate}
\end{thm}

Part (1) bounds, almost surely and simultaneously for all $s$, the dimension of every speed set; part (2) shows that for symmetric walks with $1<\lambda\le R$ this bound is attained almost surely at each fixed speed $s$ with $I(s)\le\log\lambda$. On free groups with symmetric nearest-neighbour walks (Section~\ref{sec:example:free}), the equality $\dimH\Lambda_s=f(s)/\log a$ for $1<\lambda\le R$ is due to Lai, Ma and Wang \cite[Thm.~1.1]{lai_multifractal_2024}. They obtain it almost surely simultaneously for all speeds, and also at speed $0$ for $\lambda=R$, under an exponential moment of the offspring law. Theorem~\ref{thm:spectrum}(2) extends the fixed-speed statement to all non-elementary hyperbolic groups and all symmetric, finitely supported, admissible walks. Their Question~1 \cite{lai_multifractal_2024} asks for the spectrum on hyperbolic groups almost surely simultaneously for all speeds, including speed $0$. What we prove is the formula $\dimH\Lambda_s=f(s)/\log a$ at each fixed speed $s>0$ with $I(s)\le\log\lambda$, for symmetric, finitely supported, admissible walks and $1<\lambda\le R$, hence almost surely for countably many speeds simultaneously; we do not claim the lower bound simultaneously for all $s$. Question~1 as posed, almost surely simultaneously for all speeds and including speed $0$, remains open.

Part (2) includes the transience threshold $\lambda=R$, and under its hypotheses, for every fixed speed $s>0$ with $I(s)=\log\lambda$, almost surely the speed set is non-empty and has dimension zero. Symmetry cannot be dropped in (2) (Remark~\ref{rem:lb:hyp}).

The dimension of the limit set is known:
\begin{equation}\label{eq:dimLambda}
\dimH\Lambda=\begin{cases}\omega(\lambda)/\log a, & 1<\lambda\le R,\ \mu\text{ symmetric \cite{sidoravicius_limit_2023,dussaule_branching_2025}},\\[1mm]
v/\log a, & \lambda>R\quad(\text{then }\Lambda=\dG,\ \text{Lemma~\ref{lem:recurrent}}).\end{cases}
\end{equation}
The first line was stated by Sidoravicius, Wang and Xiang for $\lambda<R$ \cite[Thm.~1.2]{sidoravicius_limit_2023}. Dussaule, Wang and Yang point out a gap in the lower-bound argument there and prove it for all $1\le\lambda\le R$ \cite[Thm.~1.2 and Cor.~1.5]{dussaule_branching_2025}. Corollary~\ref{cor:limitset} below gives a new proof. Since $\mu_\infty$ is carried by $\Lambda$, $\dim\mu_\infty\le\dimH\Lambda$.

\needspace{10\baselineskip}
\begin{thm}[The gap]\label{thm:gap}
Almost surely:
\begin{enumerate}[label=(\arabic*)]
\item if $\mu$ is symmetric and $1<\lambda\le R$, then $\dim\mu_\infty<\dimH\Lambda$;
\item if $\lambda>R$, then $\dim\mu_\infty=\dimH\Lambda$ if and only if $\lambda\ge e^h$ and $h=\ell v$.
\end{enumerate}
In particular, if $\Gamma$ is not virtually free, then $\dim\mu_\infty<\dimH\Lambda$ for every $\lambda>R$.
\end{thm}

So, almost surely, the bulk of the population never carries the full dimension of the limit set for symmetric walks in the transient regime; for $\lambda>R$ it does so if and only if $\lambda\ge e^h$ and $h=\ell v$, which is impossible unless $\Gamma$ is virtually free. Figure~\ref{fig:regimes} shows the free group, where the gap closes; Section~\ref{sec:example:surface} treats a surface group, where it stays open but is small.

The new statement is the strict inequality in part (1). Its proof needs only a lower bound for $\dimH\Lambda$, which Theorem~\ref{thm:spectrum}(2) provides: $\dimH\Lambda\ge\dimH\Lambda_{\ell-\eps}=f(\ell-\eps)/\log a$. On the other hand, $\dim\mu_\infty=f(\ell)/\log a$ by Theorem~\ref{thm:measure} and the inequality $h\ge\log R\ge\log\lambda$. Symmetry enters Theorem~\ref{thm:gap}(1) through Theorem~\ref{thm:spectrum}(2) and through this inequality. The key estimate is the bound $I(\ell-\eps)=O(\eps^2)$ (Lemma~\ref{lem:quadratic}): slowing down slightly below $\ell$ costs nothing at first order, while it increases $f$. This bound also follows from the second-order expansion of $I$ at $\ell$ due to Aoun, Mathieu and Sert \cite{aoun_random_2022}; we include a short self-contained proof from the central limit theorem of Benoist and Quint \cite{benoist_central_2016}. Part (2) follows from Theorem~\ref{thm:measure}: by Tanaka, $h=\ell v$ holds if and only if $\pi$ is comparable to the Hausdorff measure of $(\dG,d_a)$ \cite[Thm.~1.1]{tanaka_hausdorff_2017}, and by Gou\"ezel, Math\'eus and Maucourant this fails unless $\Gamma$ is virtually free \cite[Thm.~1.5]{gouezel_entropy_2018}.

\begin{figure}[ht]
\centering
\includegraphics[width=0.66\textwidth]{regimes_groups.pdf}
\caption{Simple random walk on $\FF_2$, metric $3^{-|\xi\wedge\eta|}$: $\dimH\Lambda$ (solid) and $\dim\mu_\infty$ (dashed) against $\log\lambda$. Dotted lines: the transience threshold $\lambda=R$, where $\dimH\Lambda$ jumps from $\frac12$ (filled circle) to $1$, and the entropy threshold $\lambda=e^h=\sqrt3$, where the gap closes (open square).}
\label{fig:regimes}
\end{figure}

For symmetric walks, $I$ and $f$ are Legendre transforms of the Green growth rate.

\needspace{7\baselineskip}
\begin{prop}[Legendre duality]\label{prop:duality}
Let $\mu$ be symmetric. Then $I(0)=\log R$, and
\[
I(s)=\sup_{0<z\le R}\big(\log z-s\,\omega(z)\big)\quad(s\ge0),\qquad f(s)=\inf_{0<z\le R}\Big(\omega(z)+\frac{\log(\lambda/z)}{s}\Big)\quad(s>0).
\]
If $1<\lambda\le R$, then $\sup_{s>0}f(s)=\omega(\lambda)$.
\end{prop}

On free groups the duality $I(s)=\sup_z(\log z-s\omega(z))$ is Lalley's formula \cite[\S7]{lalley_finite_1993}, which gives the rate function as the Legendre transform of a pressure function, identified with $\omega$ as in \cite[(2.12), (2.20)]{lai_multifractal_2024}; $I(0)=\log R$ and $\sup_sf=\omega(\lambda)$ are in \cite{lai_multifractal_2024}. Our proof of Proposition~\ref{prop:duality} does not use hyperbolicity: with $I$ defined as the Legendre transform of the logarithmic moment generating function of $|S_n|$, Proposition~\ref{prop:duality} holds for every symmetric, finitely supported, admissible $\mu$ on a finitely generated non-amenable group (Remark~\ref{rem:nonamenable}). In particular it contains a proof of $I(0)=\log R$, which is stated without proof in \cite[App.~C]{boulanger_large_2023}.

The spectrum links the two boundary objects (Figure~\ref{fig:spectrum}). Since $I(\ell)=0$, the value of $f/\log a$ at the typical speed $\ell$ is $\log\lambda/(\ell\log a)$; this is $\dim\mu_\infty$ when $\lambda\le e^h$. For symmetric $\mu$ and $1<\lambda\le R$, the supremum of $f/\log a$ is $\omega(\lambda)/\log a$, which is $\dimH\Lambda$ by Corollary~\ref{cor:limitset}. For $\lambda<R$ this supremum is attained only at speeds $s^*<\ell$; for $\lambda=R$ it is approached only as $s\downarrow0$ (Remark~\ref{rem:sstar}). The bulk of the population travels at speed $\ell$, while the dimension of $\Lambda$ is carried by slower rays, whose shadows on the boundary shrink more slowly: by Theorem~\ref{thm:spectrum}(2), $\dimH\Lambda_{s^*}=\dimH\Lambda$ for $\lambda<R$.

\needspace{4\baselineskip}
\begin{cor}[The limit set]\label{cor:limitset}
If $\mu$ is symmetric and $1<\lambda\le R$, then almost surely $\dimH\Lambda=\dimH\bigcup_{s>0}\Lambda_s=\omega(\lambda)/\log a=\sup_{s>0}f(s)/\log a$.
\end{cor}

This is the first line of \eqref{eq:dimLambda}. What is new is the proof, which differs from those of \cite{sidoravicius_limit_2023,dussaule_branching_2025}: it uses neither Ancona inequalities nor purely exponential growth. The lower bound comes from Theorem~\ref{thm:spectrum}(2), the upper bound from an occupation estimate for the Green function at $R$ (Section~\ref{sec:ls}). For the upper bound we reproduce Gou\"ezel's bound $\sup_n\sum_{|x|=n}G_R(e,x)^2<\infty$ \cite[Lemma~2.5]{gouezel_local_2014} and, at $\lambda=R$, the identification of $\omega(R)=\lim_{z\uparrow R}\omega(z)$ with the growth rate of $\sum_{|x|=n}G_R(e,x)$ \cite[Lemma~3.2, Cor.~3.4]{dussaule_branching_2025} (Proposition~\ref{prop:ls:super}).

In terms of $f$, the two lines of \eqref{eq:dimLambda} combine, for symmetric $\mu$ and every $\lambda>1$, to $\dimH\Lambda=\min\big(\sup_{s>0}f(s),v\big)/\log a$: for $\lambda\le R$, $\sup_{s>0}f(s)=\omega(\lambda)\le\omega(R)\le v$ by Proposition~\ref{prop:duality} and Lemma~\ref{lem:omega}; for $\lambda>R$, $f(s)\to\infty$ as $s\downarrow0$, because $I\le I(0)=\log R<\log\lambda$ on $[0,\ell]$.

\subsection{Examples}\label{sec:example}

\subsubsection{Free groups}\label{sec:example:free}

\begin{figure}[t]
\centering
\includegraphics[width=0.66\textwidth]{spectrum_groups.pdf}
\caption{The bound $\min(f(s)/\log3,1)$ on $\dimH\Lambda_s$ (Theorem~\ref{thm:spectrum}(1)) for simple random walk on $\FF_2$, $\lambda\in\{1.05,1.1,R,1.5\}$. Filled dots: the maximum $\omega(\lambda)/\log3=\dimH\Lambda$, attained at $s^*<\ell$; for $\lambda=R$ the supremum $\frac12$ is approached as $s\downarrow0$ (dot at $s=0$). Open squares: the value at the typical speed $\ell=\frac12$, which is $\dim\mu_\infty$. For $\lambda=1.5>R$ the curve is only an upper bound ($\Lambda=\partial\FF_2$).}
\label{fig:spectrum}
\end{figure}

Let $\Gamma=\FF_d$, $d\ge2$, with free generators $g_1,\dots,g_d$, and let $\cA=\{g_i^{\pm1}\}$. For a reduced word $\xi$ write $\xi|_m$ for its prefix of length $m$ and $\xi\wedge\eta$ for the longest common prefix. We use the metric $d_a(\xi,\eta)=a^{-|\xi\wedge\eta|}$ on $\partial\FF_d$, which is an ultrametric for every $a>1$. Its closed balls are the cylinders $[x]$ of ends beginning with $x$, and $a=2d-1$ normalises $\dim\partial\FF_d=1$. A \emph{symmetric nearest-neighbour walk} is a measure with $\mu(g)=\mu(g^{-1})>0$ for $g\in\cA$, supported on $\cA\cup\{e\}$.

\paragraph{Simple random walk.} For $\mu$ uniform on $\cA$, the distance $|S_n|$ is a reflected random walk on $\{0,1,2,\dots\}$ that steps up with probability $\frac{2d-1}{2d}$. Hence
\[
R=\frac d{\sqrt{2d-1}},\qquad\ell=\frac{d-1}d,\qquad h=\ell\log(2d-1)=\ell v,
\]
the harmonic measure is the uniform measure on reduced words, and $I$ is the Cram\'er function of a $\pm1$ walk with up-probability $\frac{2d-1}{2d}$:
\[
I(s)=\frac{1+s}2\log\frac{d(1+s)}{2d-1}+\frac{1-s}2\log\big(d(1-s)\big),\qquad 0\le s\le1 ,
\]
($0\log0=0$; $I=+\infty$ outside $[0,1]$), with $I(0)=\log R$, as Proposition~\ref{prop:duality} predicts. The generating function of the first hitting time $\vartheta$ of the generator $g_1$ is
\[
F_{g_1}(z)=\sum_nz^n\PP(\vartheta=n)=\frac{d}{(2d-1)z}\Big(1-\sqrt{1-z^2/R^2}\Big),\qquad 0<z\le R,
\]
and $\omega(z)=\log((2d-1)F_{g_1}(z))$; in particular $\omega(1)=0$ and $\omega(R)=\frac12\log(2d-1)$. The speeds are parametrised by $s(z)=1/(z\omega'(z))=\sqrt{1-z^2/R^2}$, and $f(s(z))=\omega(z)+\log(\lambda/z)/s(z)$ for $0<z<R$ (Proposition~\ref{prop:backbone}(d)). With $a=2d-1$,
\[
\dim\mu_\infty=\min\Big(\frac{\log\lambda}{\ell\log(2d-1)},1\Big),\qquad
\dimH\Lambda=\begin{cases}\dfrac{\omega(\lambda)}{\log(2d-1)},&1<\lambda\le R,\\[2mm] 1,&\lambda>R.\end{cases}
\]
This is the setting of Lai, Ma and Wang \cite{lai_multifractal_2024}. For simple random walk the formula for $\dimH\Lambda$ is the isotropic case of Hueter and Lalley \cite[Thm.~1]{hueter_anisotropic_2000}, who assume a geometric offspring law, and that $f$ is maximal at a speed $s^*<\ell$, with the supremum approached as $s\downarrow0$ when $\lambda=R$, is observed in \cite{lai_multifractal_2024}. New here are the values at $\ell$, which are $\dim\mu_\infty$, and the comparison with $\pi$.

Table~\ref{tab:F2} and Figures~\ref{fig:regimes} and \ref{fig:spectrum} give the numbers for $\FF_2$; for $\lambda=1.1$, for instance, the maximum in Figure~\ref{fig:spectrum} is attained at $s^*=0.304$, with $\dimH\Lambda=0.214$, and the value at $\ell$ is $\dim\mu_\infty=0.174$. These numbers illustrate Theorems~\ref{thm:measure}--\ref{thm:gap}. By Theorem~\ref{thm:spectrum}(2), for $\lambda\le R$ the curves of Figure~\ref{fig:spectrum} give, almost surely for each fixed $s>0$ with $I(s)\le\log\lambda$, the actual dimension $\dimH\Lambda_s$.

\begin{table}[ht]
\centering
\begin{tabular}{lllll}
\toprule
$\lambda$ & regime & $\dim\mu_\infty$ & $\dimH\Lambda$ & $\mu_\infty$ and $\pi$\\
\midrule
$1.1$ & transient & $0.174$ & $0.214$ & singular\\
$R\approx1.155$ & transient (threshold) & $0.262$ & $0.5$ & singular\\
$1.5$ & recurrent & $0.738$ & $1$ & singular\\
$\sqrt3\approx1.732$ & recurrent (entropy threshold) & $1$ & $1$ & singular\\
$2$ & recurrent & $1$ & $1$ & abs.\ continuous\\
\bottomrule
\end{tabular}
\caption{Simple random walk on $\FF_2$, metric $3^{-|\xi\wedge\eta|}$ (Theorems~\ref{thm:measure} and \ref{thm:gap}, and \eqref{eq:dimLambda}).}
\label{tab:F2}
\end{table}

\subsubsection{A surface group}\label{sec:example:surface}

Let $\Gamma=\langle g_1,g_2,g_3,g_4\mid[g_1,g_2][g_3,g_4]\rangle$ be the genus-$2$ surface group and $\mu$ uniform on $\cS=\{g_i^{\pm1}\}$. As $\Gamma$ is not virtually free, $\dim\mu_\infty<\dimH\Lambda$ for every $\lambda>1$ (Theorem~\ref{thm:gap}). For $\lambda\ge e^h\approx4.28$, $\Lambda=\dG$ and the ratio is $\dim\mu_\infty/\dimH\Lambda=h/(\ell v)$. We know of no closed formula for $\rho$, $\ell$ or $h$. Table~\ref{tab:surface} lists rigorous bounds and Monte Carlo estimates. They give $0.99784\le h/(\ell v)<1$, with estimate $0.99958$. So the gap, which exists by the theorem of Gou\"ezel, Math\'eus and Maucourant, is at most $0.22\%$, and about $0.04\%$ by the estimate. For simple random walk on the reflection group of the regular right-angled pentagon the Monte Carlo estimate, by the methods described below ($1.6\times10^6$ walks for $\ell$, $1.6\times10^7$ samples for $h$), is $h/(\ell v)\approx0.977$, a gap of about $2.3\%$.

\begin{table}[!htb]
\centering\small
\begin{tabular}{lll@{\qquad}lll}
\toprule
 & rigorous & Monte Carlo & & rigorous & Monte Carlo\\
\midrule
$v$ & $1.9430254\ldots$ & & $h/(\ell v)$ & $[0.99784,\,1)$ & $0.99958(2)$\\
$R$ & $[1.50871,\,1.50882]$ & & $e^h$ & $[4.2755,\,4.2890]$ & $4.2812$\\
$\ell$ & $[0.747753,\,0.749369]$ & $0.74875(2)$ & $\ell_\HH$ & $[1.690771,\,1.691313]^*$ & $1.69104(4)$\\
$h$ & $[1.452903,\,1.456042]$ & $1.454226(12)$ & $h/\ell_\HH$ & $[0.85903,\,0.86118]^*$ & $0.85996(2)$\\
\bottomrule
\end{tabular}
\caption{Simple random walk on the genus-2 surface group: rigorous bounds and Monte Carlo estimates (numerical, not bounds; standard error in the last digits, for $h$ see below). $\ell_\HH$ is the drift in $\HH^2$ (see below). ${}^*$Computer-assisted. Sources and methods are given in the text below.}
\label{tab:surface}
\end{table}

\paragraph{Sources for Table~\ref{tab:surface}.} $e^v$ is the largest root of $x^4-6x^3-6x^2-6x+1$ (Cannon's growth series; $v$ is in \cite[Ex.~2.3]{gouezel_sharp_2015}). The bounds for $\rho$ are from \cite[Thm.~1.1]{gouezel_numerical_2015} and \cite{nagnibeda_upper_1997}; those for $\ell$ and $h$ from \cite[Ex.~2.3]{gouezel_sharp_2015}; $h<\ell v$ is \cite[Thm.~1.5]{gouezel_entropy_2018}. The bounds for $\ell_\HH$ are from \cite[Thm.~1]{pollicott_groups_2023}, stated for the Bolza and Gutzwiller side-pairing groups of the same octagon, whose simple random walks induce the same walk on the tiles as ours. That proof is computer-assisted, and its details are announced there to appear elsewhere; the bounds for $h/\ell_\HH$ inherit this status. Other entries are derived and rounded outwards. The Monte Carlo estimates use $1.6\times10^6$ walks of $2000$ steps with exact word lengths. Here $\ell$ is the mean of $(|S_{2000}|-|S_{1000}|)/1000$, and $\ell_\HH$ likewise with $d(o,S_no)$. The entropy $h$ is the mutual information of the first step and the limit point, estimated from $6.4\times10^7$ samples through the first walls crossed by the geodesic ray to the limit point. Its uncertainty combines the standard error ($3\times10^{-6}$) with the width ($1.2\times10^{-5}$) of a two-sided Monte Carlo bracket.

\begin{figure}[t]
\centering
\includegraphics[width=0.66\textwidth]{spectrum_surface.pdf}
\caption{The bound $\min(f(s)/v,1)$ on $\dimH\Lambda_s/\dimH\dG$ for simple random walk on the genus-$2$ surface group, $\lambda\in\{1.1,1.3,R,2.5\}$; numerical. Filled dots: the maximum $\omega(\lambda)/v$, at $s^*<\ell$; open squares: the value at $\ell$. For $\lambda=2.5>R$ (dotted) only an upper bound.}
\label{fig:spectrum:surface}
\end{figure}

Figure~\ref{fig:spectrum:surface} shows $f(s)/v$ for $\lambda\in\{1.1,1.3,R,2.5\}$, the analogue of Figure~\ref{fig:spectrum}; for a visual metric $d_a$ of the word metric, $v/\log a=\dimH\dG$. By Theorem~\ref{thm:spectrum}(2), for $\lambda\le R$ the curves give, almost surely for each fixed $s>0$ with $I(s)\le\log\lambda$, the ratio $\dimH\Lambda_s/\dimH\dG$; for $\lambda=2.5>R$ only the upper bound of Theorem~\ref{thm:spectrum}(1); and $\Lambda_s=\emptyset$ where $I(s)>\log\lambda$. Here $I$ is numerical (a tilted particle filter for $\psi$ and a Legendre transform, validated on $\FF_2$ against the closed formula), accurate to about $3\times10^{-5}$ on $[0.04,1]$, except for $I(0)=\log R$ (Table~\ref{tab:surface}) and the exact value $I(1)=\log8-\log\gamma$, with $\gamma$ the largest root of $x^4-6x^3-6x^2-7x+2$, the growth rate of the number of geodesic words. As on $\FF_2$, for $\lambda<R$ the maximum $\dimH\Lambda$ is attained at a speed $s^*<\ell$ and exceeds the value $\dim\mu_\infty$ at $\ell$ (numerically, for $\lambda=1.3$: $s^*\approx0.51$, and $0.2115$ against $0.1803$). For $\lambda=R$ the supremum $\omega(R)/v$ is approached as $s\downarrow0$, and numerically $0.488\le\omega(R)/v\le0.5$: the lower bound is the computed value of $f(0.04)/v$, rounded down to allow for the errors of $I$ and $\log R$, as $f\le\omega(R)$ by Proposition~\ref{prop:duality} with $z=R$, and $\omega(R)\le v/2$ (as in \cite[Cor.~3.5]{dussaule_branching_2025}) holds because $\sum_{|x|=n}G_R(e,x)\le(B_2\,\#\{x:|x|=n\})^{1/2}$ by Cauchy--Schwarz and Proposition~\ref{prop:ls:super}(c), while the growth rate of the left side is $\omega(R)$ by Proposition~\ref{prop:ls:super}(b).

\paragraph{The round metric.} $\Gamma$ acts on the disc model of $\HH^2$ by side pairings of the regular octagon with angles $45^\circ$ centred at $o=0$, and $\dG\cong S^1$. The chordal metric $|\xi-\eta|=2e^{-(\xi|\eta)_o}$, with $(\xi|\eta)_o$ the Gromov product in $\HH^2$, is visual for $d(\gamma o,\gamma'o)$. With $\ell_\HH=\lim_nd(o,S_no)/n$, $\pi$ is exact dimensional on $S^1$ with $\dim\pi=h/\ell_\HH$ \cite[Thm.~1.1]{tanaka_dimension_2019}. Theorem~\ref{thm:measure}(3) does not involve a metric: for $\lambda>e^h$, almost surely $\mu_\infty\ll\pi$. Since the balls of $S^1$ are centred intervals in an angular coordinate, the Besicovitch differentiation theorem \cite[Ch.~2]{mattila_geometry_1995} gives $\mu_\infty(B(\xi,r))/\pi(B(\xi,r))\to\frac{d\mu_\infty}{d\pi}(\xi)\in(0,\infty)$ for $\mu_\infty$-a.e.\ $\xi$. Hence, almost surely, $\mu_\infty$ is exact dimensional on $S^1$ with $\dim\mu_\infty=h/\ell_\HH$, which lies in $[0.85903,0.86118]$ by the bounds of Table~\ref{tab:surface} (using \cite{pollicott_groups_2023}), and it is singular with respect to Lebesgue measure. For $\lambda\le e^h$ we expect $\log\lambda/\ell_\HH$; our proof of Theorem~\ref{thm:measure}(1) is written for word metrics. The inequality $h<\ell_\HH$ follows from these (computer-assisted) bounds, and independently from \cite[Thm.~1.2]{kosenko_fundamental_2021} (or Thm.~1.1 there, for the reflection group of the octagon). Pollicott--Vytnova and Kosenko treat other groups acting simply transitively on the tiles of the same tiling, whose simple random walks induce the same walk on the tiles as ours. Singularity of $\pi$ with respect to Lebesgue measure has recently been announced for all finitely supported admissible walks on cocompact Fuchsian groups \cite{kosenko_singularity_2026,benard_proof_2026} (unrefereed preprints).

For branching Brownian motion in $\HH^2$ (generator $\frac12\Delta_\HH$) with branching rate $\beta$, in contrast, the limit measure has dimension $\min(2\beta,1)$ and is absolutely continuous with respect to Lebesgue measure for $\beta>\frac12$ \cite[Thm.~1.1, $c=\frac12$]{geldbach_hyperbolic_2026}. The harmonic measure of Brownian motion is Lebesgue measure. Its Furstenberg--Lyons--Sullivan discretisation \cite{furstenberg_random_1971,lyons_function_1984} is a random walk on $\Gamma$ with the same harmonic measure, so its entropy equals its hyperbolic drift, but its step law charges every element of $\Gamma$ \cite[proof of Thm.~1.7, Cor.~1.9]{tanaka_dimension_2019}. So, at the level of harmonic measure, what separates the two models is the finite support of $\mu$, not the discreteness of time. Theorem~\ref{thm:measure} assumes finite support, so branching random walks driven by such a walk are not covered.

\subsection{Strategy of the proofs}\label{sec:method}

Lower bounds on local dimensions and absolute continuity come from a first moment \emph{conditional on the spine}. Under the size-biased measure a marked ray, the spine, performs a random walk, and the subtrees hanging off it are independent copies of the process. The ball around the endpoint of the spine is determined by the spine, so the conditional expected mass that the subtrees put on it is an explicit series over the branching times. We bound it by the one-hit inequality $\pi_y(B)\le\pi(B)/F(e,y)$ and by the Green speed $-\log F(e,S_k)\sim hk$ along the walk, due to Blach\`ere, Ha\"issinsky and Mathieu \cite{blachere_asymptotic_2008}. Here $\pi_y$ is the harmonic measure of the walk started at $y$, and $F(e,y)$ is the probability that the walk from $e$ ever visits $y$. The lower bound and absolute continuity thus avoid second moments and Ancona-type estimates, and this is why no symmetry is needed in Theorem~\ref{thm:measure}. At $\lambda=e^h$ the dimensions of $\mu_\infty$ and $\pi$ agree, and singularity is invisible at the exponential scale. There we use instead the recurrence of a centred Radon--Nikodym cocycle of harmonic measure along the spine (Atkinson's theorem; Proposition~\ref{prop:crit}).

Theorem~\ref{thm:spectrum}(1) is a first-moment covering by shadows, made simultaneous in $s$ by countably many speed windows. For Theorem~\ref{thm:spectrum}(2) we build, inside the branching random walk, a branching process of particles that realise the large deviation lower bound for $|S_n|/n$ blockwise. A finite set of loxodromic elements inserted between the blocks keeps consecutive blocks aligned, so that rays of the embedded process have speed exactly $s$. Its martingale limit gives a measure on $\Lambda_s$. The multiplicity of shadows is controlled by a first moment over pairs of rays, using only $P^n(x,y)\le\rho^n$ at a single time. The upper bound in Corollary~\ref{cor:limitset} is a first-moment covering by shadows of last exits of ancestral paths from balls. No Ancona inequalities, local limit theorems or thermodynamic formalism are used.

\subsection{Relation to previous work}\label{sec:related}

Existence of $\mu_\infty$ and the identity $\EE[W\mu_\infty]=\pi$, where $W=\lim_nZ_n\lambda^{-n}$, are due to Kaimanovich and Woess \cite{kaimanovich_limit_2023} and Candellero and Hutchcroft \cite{candellero_boundary_2023}. The latter work on the Martin compactification, which for finitely supported $\mu$ on a hyperbolic group is $\bG$ by Ancona's theorem. The dimension of $\Lambda$ is due to Sidoravicius, Wang and Xiang \cite{sidoravicius_limit_2023} and to Dussaule, Wang and Yang \cite{dussaule_branching_2025}, who also treat relatively hyperbolic groups; Hueter and Lalley \cite{hueter_anisotropic_2000} treated regular trees. What we add is the comparison with $\mu_\infty$ (Theorem~\ref{thm:gap}) and a new proof of their formula (Corollary~\ref{cor:limitset}).

For the speed spectrum on free groups \cite{lai_multifractal_2024} and its Question~1, see the discussion after Theorem~\ref{thm:spectrum}; Theorem~\ref{thm:spectrum} and Proposition~\ref{prop:duality} give the upper bound and the Legendre structure on hyperbolic groups. The alignment of blocks uses Schottky-type sets and chains of aligned points as in Gou\"ezel \cite{gouezel_local_2014,gouezel_exponential_2022} and Boulanger, Mathieu, Sert and Sisto \cite{boulanger_large_2023}; we include the short proofs we need. From the theory of random walks on hyperbolic groups we use the exact dimension $h/\ell$ of harmonic measure (Tanaka \cite{tanaka_dimension_2019}), the Green speed (Blach\`ere, Ha\"issinsky and Mathieu \cite{blachere_asymptotic_2008}), the large deviation principle \cite{boulanger_large_2023}, the central limit theorem \cite{benoist_central_2016}, and the equality case of the fundamental inequality $h\le\ell v$ (Tanaka \cite{tanaka_hausdorff_2017}, Blach\`ere, Ha\"issinsky and Mathieu \cite{blachere_harmonic_2011}, Gou\"ezel, Math\'eus and Maucourant \cite{gouezel_entropy_2018}).

For branching Brownian motion in $\HH^2$, \cite{geldbach_hyperbolic_2025} showed $\dim\mu_\infty=2\beta\wedge1$ for branching rate $\beta$. The conjecture at the end of \cite[\S5]{geldbach_hyperbolic_2025} predicted the cap $\dim\dG$ on hyperbolic groups; Theorem~\ref{thm:measure} shows that the correct cap is $\dim\pi$ (Remark~\ref{rem:correction}). The companion paper \cite{geldbach_hyperbolic_2026} treats branching Brownian motion with drift in $\HH^2$, where the limit measure, the limit set and the speed spectrum are explicit. The speed spectrum is the group analogue of the multifractal analysis of Attia and Barral \cite{attia_hausdorff_2014} for branching random walks on $\RR^d$.

\subsection{Organisation}\label{sec:organisation}

Section~\ref{sec:prelim} collects facts about hyperbolic groups, random walks and branching random walks. Theorem~\ref{thm:measure} is proved in Section~\ref{sec:proof1}, Theorem~\ref{thm:spectrum}(1) and Proposition~\ref{prop:duality} in Section~\ref{sec:proof3}, Theorem~\ref{thm:spectrum}(2) in Section~\ref{sec:lb}, Corollary~\ref{cor:limitset} in Section~\ref{sec:ls}, and Theorem~\ref{thm:gap}, which uses Theorems~\ref{thm:measure} and \ref{thm:spectrum}, in Section~\ref{sec:proof2}.

\section{Preliminaries}\label{sec:prelim}

This section collects the geometric and probabilistic inputs: facts on hyperbolic groups and shadows (\S\ref{sec:prelim:geom}), on the random walk and its harmonic measure (\S\ref{sec:prelim:rw}), and on the spine decomposition of the branching random walk (\S\ref{sec:prelim:spine}). Throughout, $\Gamma$ is a non-elementary hyperbolic group and $\mu$ a finitely supported admissible probability measure on $\Gamma$. We put $r_\mu=\max\{|x|:x\in\supp\mu\}$ and $\mu_{\min}=\min\{\mu(x):x\in\supp\mu\}$. Constants called $C$ may change from line to line.

\subsection{Hyperbolic geometry}\label{sec:prelim:geom}

We write $d(x,y)=|x^{-1}y|$ for the word metric and $\bG=\Gamma\cup\dG$ for the compactification, and we fix $\Delta\ge0$ such that the Cayley graph of $(\Gamma,\cS)$ is $\Delta$-hyperbolic. We use the following standard facts (see \cite{ghys_sur_1990}). For $x,y,z\in\bG$, $(x|z)\ge\min\{(x|y),(y|z)\}-\Delta'$, with $\Delta'$ depending only on $\Delta$; for a finite chain $y_0,\dots,y_N$ in $\Gamma$, $(y_0|y_N)\ge\min_{i<N}(y_i|y_{i+1})-\Delta'\lceil\log_2N\rceil$; and $(y|y')\ge|y|-L$ if $d(y,y')\le L$. A sequence $x_n\in\Gamma$ converges to $\xi\in\dG$ iff $(x_n|\xi)\to\infty$. For $x\in\Gamma$ and $r\ge0$ let
\[
U(x,r)=\{\eta\in\dG:(x|\eta)\ge r\};
\]
then $\diam_{d_a}U(x,r)\le C_a'a^{-r}$. The action of $\Gamma$ on $\bG$ has the convergence property: if $x_n\to\zeta\in\dG$ and $x_n^{-1}\to\zeta'$, then $x_n\eta\to\zeta$ for all $\eta\ne\zeta'$, uniformly on compact subsets of $\bG\setminus\{\zeta'\}$. The space $(\dG,d_a)$ is Ahlfors regular of dimension $v/\log a$ for the Patterson--Sullivan measure \cite{coornaert_mesures_1993}; in particular it is \emph{doubling}: there is $N_0$ such that every closed ball of radius $r$ contains at most $N_0$ points that are pairwise more than $r$ apart.

\begin{lem}[Paths with linear speed converge]\label{lem:geom}
Let $(x_k)$ be a sequence in $\Gamma$ with $d(x_k,x_{k+1})\le L$ and $|x_k|/k\to s>0$. Then $x_k$ converges to some $\xi\in\dG$, and for every $\eps\in(0,s)$ there are $k_0$ and $C$ with $(x_k|\xi)\ge(s-\eps)k-C\log k$ for $k\ge k_0$. In particular $\xi\in U\big(x_k,(s-\eps)k-C\log k\big)$ for $k\ge k_0$.
\end{lem}

\begin{proof}
Let $k_0$ be such that $|x_j|\ge(s-\eps/2)j$ for $j\ge k_0$, take $k\ge k_0$ and put $n_i=2^ik$. For $n_i<n\le n_{i+1}$ the chain estimate applied to $x_{n_i},x_{n_i+1},\dots,x_n$, together with $(x_j|x_{j+1})\ge|x_j|-L\ge(s-\eps/2)n_i-L$ for $j\ge n_i$, gives
\[
(x_{n_i}|x_n)\ge b_i:=(s-\eps/2)n_i-L-\Delta'(\lceil\log_2n_i\rceil+1),
\]
and $b_{i+1}\ge b_i+\Delta'$ for all $i$ once $k$ is large. Fix $n\ge k$ with $n_N<n\le n_{N+1}$ and put $P_i=(x_{n_i}|x_n)$. Then $P_N\ge b_N$, and by backward induction, if $P_{i+1}\ge b_{i+1}-\Delta'$ then
\[
P_i\ge\min\{(x_{n_i}|x_{n_{i+1}}),P_{i+1}\}-\Delta'\ge\min\{b_i,\,b_{i+1}-\Delta'\}-\Delta'=b_i-\Delta' .
\]
Hence $(x_k|x_n)\ge b_0-\Delta'\ge(s-\eps)k-C\log k$ for all $n\ge k$. This tends to infinity, so $(x_n)$ converges to some $\xi\in\dG$, and $(x_k|\xi)\ge\liminf_n(x_k|x_n)-2\Delta'$.
\end{proof}

The following lemma says that a walk started at $x$ exits, with probability bounded below, through the part of the boundary that lies behind $x$ as seen from $e$. Here, for $\zeta\in\dG$ and $x\in\Gamma$, we use the Borel version $(\zeta|x):=\liminf_n(\gamma_\zeta(n)|x)$, where $\zeta\mapsto\gamma_\zeta$ is a measurable choice of geodesic ray from $e$ to $\zeta$.

\begin{lem}[Far shadows]\label{lem:farshadow}
There are $r_0<\infty$ and $c_0>0$ such that $\pi_x(O(x))\ge c_0$ for all $x\in\Gamma$, where $O(x)=\{\zeta\in\dG:(\zeta|x)\ge|x|-r_0\}$.
\end{lem}

\begin{proof}
Up to an additive constant $C\Delta'$, $(\zeta|x)=|x|-(x^{-1}\zeta|x^{-1})$. Hence $\zeta\in O(x)$ whenever $(x^{-1}\zeta|x^{-1})\le r_0-C\Delta'$, and
\[
\pi_x(O(x))=\pi(x^{-1}O(x))\ge1-\pi\{\zeta':(\zeta'|x^{-1})>r_0-C\Delta'\}.
\]
If $\zeta_0$ belongs to the last set, then every $\zeta'$ in it satisfies $(\zeta'|\zeta_0)\ge r_0-C\Delta'-\Delta'$, so the set lies in a ball $B(\zeta_0,C'a^{-r_0})$. Since $\pi$ has no atoms and $\dG$ is compact, $\sup_{\zeta_0}\pi(B(\zeta_0,C'a^{-r_0}))\to0$ as $r_0\to\infty$; choose $r_0$ with this supremum at most $\frac12$ and put $c_0=\frac12$.
\end{proof}

\subsection{Random walks}\label{sec:prelim:rw}

We collect the inputs on the $\mu$-random walk. Recall $P^n(x,y)=\PP(S_n=x^{-1}y)$, and let $\rho=\limsup_nP^n(e,e)^{1/n}$ be the spectral radius, so that $R=1/\rho$. The \emph{Green function} is $G_z(x,y)=\sum_{n\ge0}z^nP^n(x,y)$, finite for $0<z<R$ (and at $z=R$ for symmetric $\mu$, as $\Gamma$ has exponential growth \cite[Thm.~7.8]{woess_random_2000}, going back to Guivarc'h \cite[p.~85]{guivarch_loi_1980}); we also write $F(x,y)=\PP_x(S_n=y\text{ for some }n\ge0)$ for the hitting probability and $d_G(x,y)=-\log F(x,y)$ for the \emph{Green distance}. The logarithmic moment generating function of $|S_n|$ is $\psi(t)=\lim_n\frac1n\log\EE e^{t|S_n|}$ (the limit exists by Lemma~\ref{lem:psi} below), and $I=\psi^*$ is its Legendre transform; by Boulanger, Mathieu, Sert and Sisto \cite[Thm.~1.1 and Lemma~C.2]{boulanger_large_2023}, $|S_n|/n$ satisfies a large deviation principle with rate function $I$. Apart from Section~\ref{sec:lb}, we never use the large deviation lower bound: Section~\ref{sec:proof3} uses only the exponential Chebyshev upper bound, and there the identification $I=\psi^*$ and the uniqueness of the zero of $I$ are used only to obtain $\psi'(0)=\ell$, hence $\omega'(1)=1/\ell$ (Lemma~\ref{lem:omega}). The lower bound of Theorem~\ref{thm:spectrum}(2) uses the large deviation lower bound for open sets (Lemma~\ref{lem:lb:blockprob}).

Since $\Gamma$ is non-amenable, $\rho<1$ \cite{kesten_symmetric_1959} (for non-symmetric $\mu$ see \cite{woess_random_2000}). If $\mu$ is symmetric, then $P^n(x,y)=\langle\delta_x,P^n\delta_y\rangle\le\|P\|^n=\rho^n$ for all $x,y,n$, where $P$ is the (self-adjoint) Markov operator on $\ell^2(\Gamma)$ and $\|P\|=\rho$ \cite{woess_random_2000}, and $P^{2n}(e,e)^{1/(2n)}\to\rho$.

\needspace{16\baselineskip}
\begin{lem}[Inputs on the random walk]\label{lem:inputs}
Let $\mu$ be finitely supported and admissible (not necessarily symmetric).
\begin{enumerate}[label=(\alph*)]
\item \emph{(Ray approximation; Kaimanovich \cite[Thm.~7.3, \S7.4]{kaimanovich_poisson_2000}.)} Almost surely $|S_n|/n\to\ell>0$, $S_n\to S_\infty\in\dG$, and $d(S_n,\gamma_{S_\infty}([\ell n]))=o(n)$, where $\xi\mapsto\gamma_\xi$ is a measurable choice of geodesic ray from $e$ to $\xi$. In particular $|S_n|-(S_n|S_\infty)=o(n)$. Moreover $(\dG,\pi)$ is the Poisson boundary of $(\Gamma,\mu)$ \cite[Thm.~7.4]{kaimanovich_poisson_2000}.
\item \emph{(Green speed; Blach\`ere, Ha\"issinsky and Mathieu \cite[Thm.~1.1]{blachere_asymptotic_2008}.)} Almost surely $-\frac1n\log F(e,S_n)\to h$.
\item \emph{(Exact dimension of $\pi$; Tanaka \cite[Thm.~1.1]{tanaka_dimension_2019}.)} For $\pi$-a.e.\ $\xi$, $\lim_{r\to0}\log\pi(B(\xi,r))/\log r=h/(\ell\log a)$. Equivalently, $-\frac1m\log\pi(B(\xi,a^{-m}))\to h/\ell$.
\item \emph{(Large deviations; Boulanger, Mathieu, Sert and Sisto \cite[Thm.~1.1, Lemma~C.2]{boulanger_large_2023}.)} $|S_n|/n$ satisfies a large deviation principle with the convex rate function $I=\psi^*$, which vanishes only at $\ell$.
\item \emph{(Central limit theorem; Benoist and Quint \cite[Thm.~1.1]{benoist_central_2016}.)} There is $\sigma>0$ such that $(|S_n|-n\ell)/\sqrt n$ converges in law to the centred Gaussian law with variance $\sigma^2$.
\end{enumerate}
\end{lem}

\emph{Comments on the hypotheses.}
(a) Kaimanovich assumes a finite first moment and that the group generated by $\supp\mu$ is non-elementary; both hold. (b) holds for every transient walk with $H(\mu)<\infty$ on a countable group whose support generates the group (their standing hypothesis), with no symmetry assumption; admissibility gives this. (c) Tanaka assumes a finite first moment, that the semigroup generated by $\supp\mu$ is a non-elementary subgroup, which holds for admissible $\mu$, and that the space $X$ acted on is proper, geodesic and hyperbolic with $\Gamma$ of exponential growth relative to $X$ (true for the Cayley graph, and for a cocompact Fuchsian group acting on $\HH^2$); his balls are for the quasi-metric $e^{-(\xi|\eta)}$, and the comparison $d_a\asymp a^{-(\cdot|\cdot)}$ converts them. (d) BMSS assume that $\mu$ is non-elementary with a finite exponential moment; Lemma~C.2 identifies the rate function with $\psi^*$ under a strong exponential moment, which holds for finite support. (e) Benoist and Quint consider a proper quasiconvex hyperbolic space $M$ (the Cayley graph), a measure $\mu$ on $\mathrm{Isom}(M)$ with finite second moment that is non-elementary (the closed group $G_\mu$ generated by $\supp\mu$ is unbounded and has no finite orbit in $\partial M$) and non-arithmetic (there are $n$ and $g,g'\in\supp\mu^{*n}$ with different stable lengths $\ell_{\rm st}(g)=\lim_k|g^k|/k$); they prove that $(|X_n\cdots X_1|-n\ell)/\sqrt n$ converges to a non-degenerate Gaussian law. Here $G_\mu=\Gamma$, which is unbounded and, being non-elementary, has no finite orbit on $\dG$. For non-arithmeticity, take a loxodromic $g\in\Gamma$, so $\ell_{\rm st}(g)>0$, and $n,m\ge1$ with $g\in\supp\mu^{*n}$ and $e\in\supp\mu^{*m}$ (admissibility); then $g^m$ and $e=e^n$ both lie in $\supp\mu^{*nm}$ and $\ell_{\rm st}(g^m)=m\ell_{\rm st}(g)>0=\ell_{\rm st}(e)$. Finally $X_n\cdots X_1$ and $X_1\cdots X_n$ have the same law, so the statement applies to $|S_n|$.

\needspace{6\baselineskip}
\begin{lem}[Moment generating function]\label{lem:psi}
Let $\mu$ be finitely supported and admissible. For every $t\in\RR$ the limit $\psi(t)=\lim_n\frac1n\log\EE e^{t|S_n|}$ exists and is finite; $\psi$ is convex and nondecreasing, $\psi(0)=0$, and $\psi(t)\ge t\ell$ for all $t$. Moreover $\psi$ is differentiable at $0$ with $\psi'(0)=\ell$, and $I=\psi^*$ satisfies $I(\ell)=0$, is convex and lower semicontinuous, and is nonincreasing on $[0,\ell]$.
\end{lem}

\begin{proof}
Write $S_{n+m}=S_n\cdot(S_n^{-1}S_{n+m})$, with independent factors, the second distributed as $S_m$. Since $|S_{n+m}|\le|S_n|+|S_n^{-1}S_{n+m}|$, the sequence $\alpha_n=\EE e^{t|S_n|}$ is submultiplicative for $t\ge0$ and supermultiplicative for $t<0$, and Fekete's lemma gives the limit, finite since $|S_n|\le r_\mu n$. Convexity (H\"older) and monotonicity are inherited. By Jensen, $\frac1n\log \alpha_n\ge t\EE|S_n|/n$; since $\EE|S_n|/n\to\ell$, $\psi(t)\ge t\ell$. Differentiability at $0$: by Lemma~\ref{lem:inputs}(d), $\psi^*$ vanishes only at $\ell$; since $\psi(0)=0$, the subdifferential of $\psi$ at $0$ is $\{s:\psi^*(s)=0\}=\{\ell\}$. Finally $I(\ell)=\sup_t(t\ell-\psi(t))\le0$ by $\psi(t)\ge t\ell$, and $I(\ell)\ge-\psi(0)=0$; a convex function with minimum at $\ell$ is nonincreasing on $(-\infty,\ell]$.
\end{proof}

Without hyperbolicity we only know the one-sided statement $\psi'_+(0)=\ell$.

We also use two elementary facts.

\begin{lem}[One-hit inequality]\label{lem:onehit}
For all $y\in\Gamma$ and Borel $B\subseteq\dG$, $\pi(B)\ge F(e,y)\,\pi_y(B)$. For $b\in\supp\mu$, $F(e,yb)\ge\mu(b)F(e,y)$.
\end{lem}

\begin{proof}
Apply the strong Markov property at the first hitting time of $y$; for the second claim, the walk can hit $y$ and then step by $b$.
\end{proof}

All the $\pi_y$ are mutually absolutely continuous: if $\mu^{*j}(y)>0$ then $\pi=\sum_x\mu^{*j}(x)\pi_x\ge\mu^{*j}(y)\pi_y$, and $\pi_y\ge\mu^{*j'}(y^{-1})\pi$ for $j'$ with $\mu^{*j'}(y^{-1})>0$, by the same identity started at $y$. We fix Borel versions $K(y,\cdot)$ of the Radon--Nikodym derivatives $d\pi_y/d\pi$, $y\in\Gamma$, and a $\pi$-conull Borel set $\Xi_K\subseteq\dG$, invariant under $\Gamma$, on which the (countably many) cocycle identities
\begin{equation}\label{eq:cocycle}
K(xy,\zeta)=K(x,\zeta)\,K(y,x^{-1}\zeta)
\end{equation}
hold; they follow from $\pi_{xy}=x\pi_y$. For $b\in\supp\mu$ these versions can be taken to satisfy
\begin{equation}\label{eq:Kbounds}
c_\mu\le K(b,\cdot)\le1/\mu(b),\qquad c_\mu:=\min_{b\in\supp\mu}\mu^{*j_b}(b^{-1})>0,
\end{equation}
where $j_b$ is chosen with $\mu^{*j_b}(b^{-1})>0$: the upper bound is $\pi\ge\mu(b)\pi_b$ and the lower bound is $\pi_b=\sum_x\mu^{*j_b}(x)\pi_{bx}\ge\mu^{*j_b}(b^{-1})\pi$.

The next lemma identifies the mean of the cocycle $\log K$ with the entropy; equivalently, $\sum_b\mu(b)\,\mathrm{KL}(\pi_b\,\|\,\pi)=h$, i.e.\ the Furstenberg entropy of $(\dG,\pi)$ is $h$. It is the Kaimanovich--Vershik formula for the Poisson boundary \cite{kaimanovich_random_1983}; we give a short proof from the ray approximation, which is the only form in which we need it.

\begin{lem}[Boundary entropy]\label{lem:H5}
Let $\xi=S_\infty$. Then $\EE\log K(X_1,\xi)=h$, and almost surely $\frac1n\log K(S_n,\xi)\to h$.
\end{lem}

\begin{proof}
By \eqref{eq:Kbounds}, $f_0:=\log K(X_1,\xi)$ is bounded. Since $\xi\in\Xi_K$ almost surely, \eqref{eq:cocycle} gives
\[
\log K(S_n,\xi)=\sum_{i<n}\log K\big(X_{i+1},S_i^{-1}\xi\big),
\]
and $(X_{i+1},S_i^{-1}\xi)$ has the law of $(X_1,\xi)$, because $S_i^{-1}\xi=\lim_kX_{i+1}\cdots X_k$ is a function of the increments after time $i$. Thus $\log K(S_n,\xi)$ is a Birkhoff sum of $f_0$ over the (ergodic) shift of the i.i.d.\ increments, so $\frac1n\log K(S_n,\xi)\to\EE f_0$ almost surely and $\EE\log K(S_n,\xi)=n\EE f_0$. It remains to show $\EE f_0=h$.

By the Markov property at time $n$, $\PP(S_n=y,\ \xi\in B)=\mu^{*n}(y)\pi_y(B)$, so the conditional law of $S_n$ given $\xi$ is $\PP(S_n=y\mid\xi)=\mu^{*n}(y)K(y,\xi)$. Hence the conditional Shannon entropy of $S_n$ given $\xi$ is
\[
H(S_n\mid\xi)=-\EE\log\big(\mu^{*n}(S_n)K(S_n,\xi)\big)=H(\mu^{*n})-n\,\EE f_0 .
\]
Since $H(S_n\mid\xi)\ge0$ and $H(\mu^{*n})/n\to h$, we get $\EE f_0\le h$. For the converse fix $\eps>0$, let $\gamma_\xi$ be the measurable geodesic ray of Lemma~\ref{lem:inputs}(a), and let $E_n=\{d(S_n,\gamma_\xi([\ell n]))\le\eps n\}$, so $\PP(E_n)\to1$. On $E_n$, $S_n$ lies in a ball of radius $\eps n$ determined by $\xi$; on $E_n^c$ it lies in the ball of radius $r_\mu n$ about $e$. Conditioning in addition on $\mathbf 1_{E_n}$,
\[
H(S_n\mid\xi)\le\log2+\PP(E_n)\log\#B(\eps n)+\PP(E_n^c)\log\#B(r_\mu n)\le\log2+C\eps n+o(n),
\]
since $\log\#B(r)\le Cr$. Hence $\EE f_0\ge h-C\eps$, and $\eps$ is arbitrary.
\end{proof}

\begin{lem}[Martingale differentiation along partitions; {\cite[Thm.~4.3.5]{durrett_probability_2019}}]\label{lem:ratio}
Let $\cP_1\preceq\cP_2\preceq\cdots$ be finite Borel partitions of $\dG$ that generate the Borel $\sigma$-field, and write $P_m(z)$ for the atom of $\cP_m$ containing $z$. Let $\varkappa,\varkappa'$ be finite Borel measures such that $\varkappa(P)=0$ for every atom $P$ with $\varkappa'(P)=0$, and put $D_m(z)=\varkappa(P_m(z))/\varkappa'(P_m(z))$ (with $0/0:=0$). Then $D_m$ converges $(\varkappa+\varkappa')$-a.e.\ to a limit $D\in[0,\infty]$ (we put $D:=\infty$ where the limit does not exist), $\varkappa_{ac}=D\,\varkappa'$, and the singular part $\varkappa_s$ is carried by $\{D=\infty\}$. In particular $D<\infty$ $\varkappa$-a.e.\ implies $\varkappa\ll\varkappa'$, and $D=\infty$ $\varkappa$-a.e.\ implies $\varkappa\perp\varkappa'$.
\end{lem}

\begin{proof}
With $\tau=\varkappa+\varkappa'$, the densities $d\varkappa|_{\cP_m}/d\tau$ and $d\varkappa'|_{\cP_m}/d\tau$ are $[0,1]$-valued $\tau$-martingales converging to $d\varkappa/d\tau$ and $d\varkappa'/d\tau$. On $\{d\varkappa'/d\tau=0\}$ we have $d\varkappa/d\tau=1$ $\tau$-a.e., so $D=\infty$ there, and this set carries $\varkappa_s$; on the complement $D=d\varkappa_{ac}/d\varkappa'$.
\end{proof}

Such partitions exist on $\dG$: cover $\dG$ by finitely many balls of radius $2^{-m}$, disjointify, and intersect with $\cP_{m-1}$. On $\FF_d$ we take the cylinders of length $m$.

\begin{lem}[A covering lemma]\label{lem:cube}
Let $(X,d)$ be a compact doubling metric space, $\varkappa,\varkappa'$ finite Borel measures, $0<r<1$, $r_m=r^m$ and $\eps>0$. Then for $\varkappa$-a.e.\ $x$ and all large $m$, $\varkappa(B(x,r_m))\ge e^{-\eps m}\varkappa'(B(x,r_m/2))$. Consequently, if $\varkappa\ll\varkappa'$ and $\limsup_{\varrho\to0}\log\varkappa'(B(x,\varrho))/\log \varrho\le D$ for $\varkappa'$-a.e.\ $x$, then the same holds for $\varkappa$ at $\varkappa$-a.e.\ $x$.
\end{lem}

\begin{proof}
Let $E_m=\{x:\varkappa(B(x,r_m))<e^{-\eps m}\varkappa'(B(x,r_m/2))\}$; it is Borel since $x\mapsto\varkappa(B(x,\varrho))$ is upper semicontinuous for closed balls. Choose a maximal $(r_m/2)$-separated set $\{x_i\}\subseteq E_m$, which is finite by compactness; the balls $B(x_i,r_m/2)$ cover $E_m$. A point $y$ lies in $B(x_i,r_m/2)$ only if $x_i\in B(y,r_m/2)$, and there are at most $N_0$ such $x_i$. Hence
\[
\varkappa(E_m)\le\sum_i\varkappa(B(x_i,r_m))<e^{-\eps m}\sum_i\varkappa'(B(x_i,r_m/2))\le N_0e^{-\eps m}\varkappa'(X),
\]
which is summable, and Borel--Cantelli under $\varkappa$ gives the first claim. For the second, the hypothesis holds $\varkappa$-a.e.\ since $\varkappa\ll\varkappa'$; take logarithms along $r_m$, note that radii $r_m$ and $r_m/2$ give the same $\limsup$ and that interpolation between consecutive radii costs nothing, and let $\eps\downarrow0$.
\end{proof}

\subsection{The limit measure and the spine}\label{sec:prelim:spine}

For a Borel set $B\subseteq\dG$ let $M_n(B)=\lambda^{-n}\sum_{|u|=n}\pi_{Y_u}(B)$, and let $\cF_n$ be the $\sigma$-field generated by the first $n$ generations and their positions. We write $\cT$ for the genealogical tree, $\partial\cT$ for its set of rays, $\bT$ for a realisation of the branching random walk (the tree together with the positions $Y_u$) and $\Omega$ for the space of realisations. By the Kesten--Stigum theorem \cite{lyons_conceptual_1995} and $p_0=0$, $W=\lim_nZ_n\lambda^{-n}$ exists and is positive and finite almost surely, with $\EE W=1$. Let $\nu$ be the \emph{branching measure} on $\partial\cT$: $\nu(\{\bu:u_n=u\})=\lambda^{-|u|}W^{(u)}$, where $W^{(u)}$ is the limit of the normalised population of the subtree of $u$.

\begin{lem}[Peyri\`ere measure and spine; Lyons, Pemantle and Peres \cite{lyons_conceptual_1995}]\label{lem:spine}
$\QQ(d\bT,d\bu)=\PP(d\bT)\nu_{\bT}(d\bu)$ is a probability measure. Under $\QQ$ write $w_0,w_1,\dots$ for the vertices of the marked ray $\bu$ (the \emph{spine}). Then, independently over $k$: the offspring number $N_k$ of $w_k$ has the size-biased law $kp_k/\lambda$; the children of $w_k$ receive i.i.d.\ $\mu$-displacements and $w_{k+1}$ is uniform among them; and the subtrees rooted at the children of $w_k$ other than $w_{k+1}$ are independent copies of the branching random walk started at their positions. In particular $S_k:=Y_{w_k}$ is a $\mu$-random walk, and its limit $\xi:=\lim_kS_k$ has law $\pi$.
\end{lem}

The displacements are independent of the pair (tree, ray), since under $\QQ$ the ray is sampled given the tree with law $\nu_{\bT}/W$, which depends on the tree only; attaching them to the size-biased tree of \cite[\S2]{lyons_conceptual_1995} is immediate. Let $\Phi(\bu)=\lim_kY_{u_k}$, defined for $\nu$-a.e.\ ray by Lemma~\ref{lem:spine}, and $\Mi=\nu\circ\Phi^{-1}$.

\begin{lem}[Existence and identification]\label{lem:exist}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every Borel $B$, $M_n(B)$ is a nonnegative martingale bounded in $L^2$, and $M_n(B)\to\Mi(B)$ almost surely.
\item Almost surely $\lambda^{-n}\sum_{|u|=n}\delta_{Y_u}\to\Mi$ and $\mu_n\to\mu_\infty:=\Mi/W$ weakly on $\bG$, and $\EE\Mi=\pi$.
\end{enumerate}
\end{lem}

\begin{proof}
(a) Since $x\mapsto\pi_x(B)$ is $\mu$-harmonic and $\EE N=\lambda$, $\EE[M_{n+1}(B)\mid\cF_n]=M_n(B)$, and $0\le M_n(B)\le Z_n\lambda^{-n}$ is bounded in $L^2$. For a branching random walk started at $y$, $\EE[\nu(\Phi^{-1}B)]=\QQ_y(\xi\in B)=\pi_y(B)$; restricting $\nu$ to the rays through $u$, $|u|=n$, gives $\lambda^{-n}$ times the branching measure of the subtree of $u$, so $\EE[\nu(\Phi^{-1}B)\mid\cF_n]=M_n(B)$, and L\'evy's upward theorem gives $M_n(B)\to\Mi(B)$.

(b) For $\chi\in C(\dG)$ let $P\chi(x)=\int \chi\,d\pi_x$. By the convergence property and non-atomicity of $\pi$, $\pi_{x_n}=x_n\pi\to\delta_\zeta$ weakly whenever $x_n\to\zeta\in\dG$, so $P\chi$ extends continuously to $\bG$ by $\chi$. The argument of (a) gives $\lambda^{-n}\sum_{|u|=n}P\chi(Y_u)\to\int \chi\,d\Mi$ almost surely, simultaneously for $\chi$ in a countable dense subset of $C(\dG)$. Let $g\in C(\bG)$ and $\chi=g|_{\dG}$; then $g-P\chi$ is continuous on $\bG$, vanishes on $\dG$, and is therefore smaller than $\eps$ outside a finite set $A_0$. Since $\EE\sum_n\lambda^{-n}\#\{|u|=n:Y_u\in A_0\}=\sum_{y\in A_0}G_1(e,y)<\infty$ by transience, the normalised mass on $A_0$ tends to $0$ almost surely. Hence $\lambda^{-n}\sum_{|u|=n}g(Y_u)\to\int \chi\,d\Mi$, and dividing by $Z_n\lambda^{-n}\to W>0$ gives the claim for $\mu_n$. Finally $\EE\Mi(B)=\QQ(\xi\in B)=\pi(B)$.
\end{proof}

\begin{remark}\label{rem:Emu}
Also $\EE\mu_\infty=\pi$. Indeed, conditionally on $\cT$ every $Y_u$ with $|u|=n$ has law $\mu^{*n}$, because the displacements are independent of the genealogy; hence $\EE\mu_n=\mu^{*n}\to\pi$ weakly on $\bG$, and bounded convergence applies. Kaimanovich--Woess and Candellero--Hutchcroft state the identity $\EE[W\mu_\infty]=\pi$, which holds in more general models.
\end{remark}

\begin{lem}[Transfer]\label{lem:transfer}
For every jointly measurable $A\subseteq\Omega\times\dG$, $\QQ\{(\bT,\Phi(\bu))\in A\}=\EE\int\mathbf 1_A(\bT,z)\,\Mi(dz)$. Hence a property of $(\bT,\xi)$ holds $\QQ$-almost surely if and only if it holds $\PP$-almost surely for $\Mi$-a.e., equivalently $\mu_\infty$-a.e., $\xi$.
\end{lem}

\begin{proof}
By definition of $\QQ$ and $\Mi=\nu\circ\Phi^{-1}$, $\QQ\{(\bT,\Phi(\bu))\in A\}=\EE\int\mathbf1_A(\bT,\Phi(\bu))\,\nu_{\bT}(d\bu)=\EE\int\mathbf1_A(\bT,z)\,\Mi(dz)$. Taking for $A$ the exceptional set of the property gives the second statement, since $W>0$ almost surely.
\end{proof}

Let $\cG$ be the $\sigma$-field generated by the spine data: the offspring numbers $N_k$, the displacements of all children of all $w_k$, and the indices of the spine children. It determines $(S_k)$ and $\xi$. A \emph{sibling} is a child $w'$ of some $w_k$ other than $w_{k+1}$; we write $M^{(w')}$ for the endpoint measure of its subtree (of mass $W^{(w')}$).

\begin{lem}[Sibling decomposition]\label{lem:sib}
$\QQ$-almost surely:
\begin{enumerate}[label=(\alph*)]
\item $\Mi=\sum_{k\ge0}\lambda^{-(k+1)}\sum_{w'}M^{(w')}$, the inner sum over the siblings born from $w_k$;
\item conditionally on $\cG$ the $M^{(w')}$ are independent, $M^{(w')}$ is distributed as the endpoint measure of a branching random walk started at $Y_{w'}$, and $\EE_\QQ[M^{(w')}(B)\mid\cG]=\pi_{Y_{w'}}(B)$ for every random set $B=B(\bT,\bu)$ such that $\mathbf1\{z\in B(\bT,\bu)\}$ is $\cG\otimes\mathcal B(\dG)$-measurable as a function of $((\bT,\bu),z)$;
\item for every $\eps'>0$, eventually in $k$, $N_k\le e^{\eps'k}$.
\end{enumerate}
\end{lem}

\begin{proof}
(a) Splitting $\nu$ along the spine at generation $n$ leaves the remainder $\lambda^{-n}M^{(w_n)}$ of mass $\lambda^{-n}W^{(w_n)}$. Under $\QQ$, $W^{(w_n)}$ has the size-biased law $W\,d\PP$, so $\EE_\QQ W^{(w_n)}=\EE W^2<\infty$, and Markov's inequality and Borel--Cantelli give $\lambda^{-n}W^{(w_n)}\to0$. (b) The subtree of $w'$, read relative to $Y_{w'}$, is independent of $\cG$ and is an ordinary branching random walk; $M^{(w')}$ is its image under left multiplication by $Y_{w'}$. So the formula holds with $B$ frozen. (c) $\EE_\QQ N_k=\EE N^2/\lambda<\infty$; use Markov's inequality and Borel--Cantelli.
\end{proof}

\section{The limit measure: proof of Theorem~\ref{thm:measure}}\label{sec:proof1}

\emph{Strategy.} By the transfer lemma (Lemma~\ref{lem:transfer}) it suffices to study $\Mi$ near the endpoint $\xi$ of the spine, under $\QQ$. The lower bound on the local dimension (Proposition~\ref{prop:lower}) and absolute continuity for $\lambda>e^h$ (Proposition~\ref{prop:ac}) bound the conditional expectation, given the spine, of the mass of a small ball or partition atom around $\xi$, using the sibling decomposition, the one-hit inequality and the Green speed. The upper bound (Proposition~\ref{prop:upper}) uses that in each of about $\eps m$ generations the spine has, independently, a sibling whose subtree charges the ball with probability bounded below. Singularity for $\lambda<e^h$ then follows from the gap between the dimensions of $\mu_\infty$ and $\pi$; at $\lambda=e^h$ it needs the cocycle argument of Proposition~\ref{prop:crit}.

Everything is proved for $\Mi=W\mu_\infty$; since $W\in(0,\infty)$ almost surely, $\Mi$ and $\mu_\infty$ have the same null sets and the same local dimensions. By Lemma~\ref{lem:transfer}, ``$\QQ$-almost surely'' means ``$\PP$-almost surely, for $\Mi$-a.e.\ $\xi$''. We fix one visual metric $d_a$; the statement for other visual metrics follows on the same event, since $d_{a'}\asymp d_a^{\log a'/\log a}$.

\subsection{Lower bound on the local dimension}\label{sec:proof1:lower}

\begin{prop}\label{prop:lower}
$\QQ$-almost surely, $\liminf_{m\to\infty}-\frac1m\log\Mi(B(\xi,a^{-m}))\ge\min(\log\lambda,h)/\ell$. Hence, almost surely, $\ldim_{\mu_\infty}(\xi):=\liminf_{r\to0}\log\mu_\infty(B(\xi,r))/\log r\ge\min(\log\lambda,h)/(\ell\log a)$ for $\mu_\infty$-a.e.\ $\xi$.
\end{prop}

\emph{Strategy.} The ball $B_m=B(\xi,a^{-m})$ is determined by the spine, so the expected contributions of all branching times $k\le(1-\eps)m/\ell$ can be summed inside a conditional expectation before the Markov inequality is applied; no independence across scales is needed. The early branching times see $B_m$ from outside and are controlled by the one-hit inequality and the Green speed; the later ones have a small total conditional mean. Below, $\eps'$ absorbs the sub-exponential errors along the spine and $\eps$ separates early from late times.

\begin{proof}
Fix rationals $0<\eps'\ll\eps<1$ with $3\eps'<\log\lambda$ and write $B_m=B(\xi,a^{-m})$; $\mathbf1\{\zeta\in B_m\}$ is $\cG\otimes\mathcal B(\dG)$-measurable, since $\xi$ is $\cG$-measurable. By Lemma~\ref{lem:inputs}(b)--(c), Lemma~\ref{lem:sib}(c) and $\xi\sim\pi$, there is a finite $\cG$-measurable random $k_0$ such that $N_k\le e^{\eps'k}$ and $F(e,S_k)\ge e^{-(h+\eps')k}$ for $k\ge k_0$, and $\pi(B_m)\le e^{-(h/\ell-\eps')m}$ for $m\ge k_0$. Put $\bar k_m=\lfloor(1-\eps)m/\ell\rfloor$. By Lemma~\ref{lem:sib}(a),(b) and monotone convergence, $\EE_\QQ[\Mi(B_m)\mid\cG]=\sum_k\lambda^{-(k+1)}\sum_{w'}\pi_{Y_{w'}}(B_m)$. A sibling $w'$ born from $w_k$ sits at $Y_{w'}=S_kb_{w'}$, so by Lemma~\ref{lem:onehit}, $\pi_{Y_{w'}}(B_m)\le\pi(B_m)/F(e,Y_{w'})\le\pi(B_m)/(\mu_{\min}F(e,S_k))$; for $k>\bar k_m$ we use $\pi_{Y_{w'}}(B_m)\le1\le1/\mu_{\min}$. Since at most $N_k$ siblings are born from $w_k$,
\begin{align*}
\EE_\QQ[\Mi(B_m)\mid\cG]&\le\frac{\pi(B_m)}{\mu_{\min}}\sum_{k\le \bar k_m}\frac{N_k\lambda^{-(k+1)}}{F(e,S_k)}+\frac1{\mu_{\min}}\sum_{k>\bar k_m}N_k\lambda^{-(k+1)}\\
&\le C_0\,e^{-(h/\ell-\eps')m}\sum_{k\le \bar k_m}e^{k(h-\log\lambda+2\eps')}+C_0\,e^{-\bar k_m(\log\lambda-2\eps')}
\end{align*}
for $m\ge k_0$, with $C_0$ finite and $\cG$-measurable. Put $\mathsf d=\min(\log\lambda/\ell,h/\ell)$. If $\log\lambda<h$, the sum is at most $Ce^{\bar k_m(h-\log\lambda+2\eps')}$ and the first term is at most $C_0\exp\{-m[\log\lambda/\ell+\eps(h/\ell-\log\lambda/\ell)]+O(\eps')m\}\le C_0e^{-m(\mathsf d-c\eps')}$. If $\log\lambda\ge h$, the sum is at most $(\bar k_m+1)e^{2\eps'\bar k_m}$ and the first term is at most $C_0(m+1)e^{-m(h/\ell-c\eps')}$. Here $c$ depends only on $\ell$. The second term is at most $C_0e^{-m(1-\eps)(\log\lambda-2\eps')/\ell+\log\lambda}$. Since $\log\lambda/\ell\ge \mathsf d$, in both cases $\EE_\QQ[\Mi(B_m)\mid\cG]\le C_0'e^{-m((1-\eps)\mathsf d-c'\eps')}$ with $C_0'$ finite and $\cG$-measurable and $c'$ depending only on $\ell$. By the conditional Markov inequality, $\sum_m\QQ(\Mi(B_m)>e^{-m((1-\eps)\mathsf d-2c'\eps')}\mid\cG)<\infty$, and by the conditional Borel--Cantelli lemma $\Mi(B_m)\le e^{-m((1-\eps)\mathsf d-2c'\eps')}$ eventually. Hence $\liminf_m-\frac1m\log\Mi(B_m)\ge(1-\eps)\mathsf d-O(\eps')$. Let $\eps,\eps'\downarrow0$ along a sequence. Radii between $a^{-m-1}$ and $a^{-m}$ cost nothing, and Lemma~\ref{lem:transfer} transfers the statement.
\end{proof}

\subsection{Upper bound on the local dimension}\label{sec:proof1:upper}

\begin{prop}\label{prop:upper}
$\QQ$-almost surely, $\limsup_{m\to\infty}-\frac1m\log\Mi(B(\xi,a^{-m}))\le\log\lambda/\ell$.
\end{prop}

\emph{Strategy.} In each generation $k$ of a window of length about $\eps m/\ell$ beyond $m/\ell$, the spine has, independently given $\cG$, a sibling whose subtree puts mass of order $\lambda^{-k}$ into $B(\xi,a^{-m})$, with probability bounded below; so some sibling succeeds.

\begin{proof}
Let $q=\QQ(N_0\ge2)=1-p_1/\lambda>0$. On $\{N_k\ge2\}$ let $w'_k$ be the first child of $w_k$, in a fixed labelling, other than $w_{k+1}$; this choice is $\cG$-measurable. For a branching random walk from $e$ with endpoint measure $M'$ and a Borel set $A$, $\EE M'(A)=\pi(A)$ and $\EE M'(A)^2\le\EE W^2$, so the Paley--Zygmund inequality gives $\PP(M'(A)\ge\frac12\pi(A))\ge\pi(A)^2/(4\EE W^2)$. By translation, $M^{(w')}(O(Y_{w'}))$ has the law of $M'(Y_{w'}^{-1}O(Y_{w'}))$, and $\pi(Y_{w'}^{-1}O(Y_{w'}))=\pi_{Y_{w'}}(O(Y_{w'}))\ge c_0$ by Lemma~\ref{lem:farshadow}. Hence, given $\cG$, the events $E_k=\{M^{(w'_k)}(O(Y_{w'_k}))\ge c_0/2\}$, for the indices $k$ with $N_k\ge2$, are independent with conditional probabilities at least $p_*=c_0^2/(4\EE W^2)$.

\emph{Geometry.} Choose $\eps'>0$ with $(1+\eps)(\ell-\eps')>\ell$. By Lemma~\ref{lem:inputs}(a), $(Y_{w'_k}|\xi)\ge(S_k|\xi)-r_\mu-\Delta'\ge(\ell-\eps')k$ and $|Y_{w'_k}|\ge(\ell-\eps')k$ for large $k$. For $\zeta\in O(Y_{w'_k})$, $(\zeta|\xi)\ge\min\{(\zeta|Y_{w'_k}),(Y_{w'_k}|\xi)\}-\Delta'\ge(\ell-\eps')k-r_0-\Delta'$. Hence, for $k\ge(1+\eps)m/\ell$ and $m$ large we get $O(Y_{w'_k})\subseteq B(\xi,a^{-m})$.

\emph{Counting.} Let $J_m=[(1+\eps)m/\ell,(1+2\eps)m/\ell]$. Since the $N_k$ are i.i.d.\ under $\QQ$, a Chernoff bound and Borel--Cantelli give $\#\{k\in J_m:N_k\ge2\}\ge q\eps m/(2\ell)$ eventually. Hence eventually $\QQ(\text{no }E_k\text{ occurs for }k\in J_m\mid\cG)\le(1-p_*)^{q\eps m/(2\ell)}$, which is summable. So, eventually in $m$, some $k\in J_m$ satisfies $\Mi(B(\xi,a^{-m}))\ge\lambda^{-(k+1)}c_0/2\ge\lambda^{-(1+2\eps)m/\ell-2}c_0/2$. Thus the $\limsup$ is at most $(1+2\eps)\log\lambda/\ell$; let $\eps\downarrow0$ along a sequence.
\end{proof}

\subsection{Absolute continuity}\label{sec:proof1:ac}

\begin{prop}\label{prop:ac}
If $\log\lambda>h$, then almost surely $\Mi\ll\pi$.
\end{prop}

\begin{proof}
Fix nested generating finite partitions $\cP_m$ as after Lemma~\ref{lem:ratio}. Since $\EE\Mi(P)=\pi(P)$, $\Mi(P)=0$ almost surely for every $\pi$-null atom $P$, and $\QQ$-almost surely $\xi$ lies in no $\pi$-null atom. Put $D_m=\Mi(P_m(\xi))/\pi(P_m(\xi))$; the set $P_m(\xi)$ is $\cG$-measurable. By Lemmas~\ref{lem:sib} and \ref{lem:onehit}, with $\eps'<(\log\lambda-h)/3$,
\[
\EE_\QQ[D_m\mid\cG]\le\sum_{k\ge0}\frac{(N_k-1)\lambda^{-(k+1)}}{\mu_{\min}F(e,S_k)}\le C_0\sum_ke^{k(h-\log\lambda+2\eps')}<\infty,
\]
uniformly in $m$. By the conditional Fatou lemma, $\liminf_mD_m<\infty$ $\QQ$-almost surely. By Lemma~\ref{lem:ratio}, applied for $\PP$-a.e.\ realisation $\bT$ to $\varkappa=\Mi$ and $\varkappa'=\pi$, the limit $D=\lim_mD_m$ exists $\Mi$-a.e.; by Lemma~\ref{lem:transfer}, $D<\infty$ $\Mi$-a.e., almost surely. Hence $\Mi\ll\pi$.
\end{proof}

\begin{remark}\label{rem:acgen}
(a) Proposition~\ref{prop:ac} uses only the Green speed and the one-hit inequality, so its argument extends to finitely supported transient random walks on other countable groups, given a compactification on which the conclusions of Lemma~\ref{lem:exist} and of the spine convergence hold; we do not pursue this. (b) The conditioning on $\cG$ is essential: the \emph{unconditional} expectation $\EE_\QQ D_m$ need not be bounded. For binary branching and simple random walk on $\FF_2$ ($\lambda=2>\sqrt3=e^h$), on cylinders of length $m$ one has $\EE_\QQ D_m\gtrsim(9/8)^m$, because the walk runs straight for $m$ steps with probability $(3/4)^{m-1}$.
\end{remark}

\subsection{Singularity at the entropy threshold}\label{sec:proof1:crit}

\begin{prop}\label{prop:crit}
If $\log\lambda=h$, then almost surely $\Mi\perp\pi$.
\end{prop}

\emph{Strategy.} Let $D$ be the density of $(\Mi)_{ac}$ with respect to $\pi$, and let $\cC_k=\log K(S_k,\xi)-k\log\lambda$, a centred Birkhoff sum of a bounded function of the spine data. We show that $D(\xi)$ dominates $\lambda^{-1}c_\mu\sum_ke^{\cC_k}$ times independent copies of the density of an unshifted limit measure, evaluated at points frozen by the spine. If $(\Mi)_{ac}\ne0$ with positive probability, these copies are bounded below with probability bounded below; by Atkinson's recurrence theorem $\cC_k$ returns to a bounded window infinitely often, so infinitely many terms are bounded below, $D(\xi)=\infty$, and $\Mi\perp\pi$, a contradiction. In the first step we condition on the spine \emph{except} its future increments.

\begin{proof}
\emph{The cocycle along the spine.} Let $\theta$ be the shift on the i.i.d.\ sequence $(\varsigma_k)_{k\ge0}$ of spine data, $\varsigma_k=(N_k,\text{index of }w_{k+1},\text{displacements of the children of }w_k)$. Then $\zeta_k:=S_k^{-1}\xi$ is a function of $(\varsigma_j)_{j\ge k}$ and $\zeta_k\sim\pi$. Let $X_1=S_1$ be the first spine increment and $f_0=\log K(X_1,\zeta_0)$, which is bounded by \eqref{eq:Kbounds}. By \eqref{eq:cocycle}, $\log K(S_k,\xi)=\sum_{i<k}f_0\circ\theta^i$, and by Lemma~\ref{lem:H5} (the spine is a $\mu$-random walk), $\EE_\QQ f_0=h$. Hence
\[
\cC_k:=\log K(S_k,\xi)-k\log\lambda
\]
is the Birkhoff sum of the bounded function $f_0-\log\lambda$, which has mean $0$.

\emph{A lower bound for the density.} Let $\cP_m$, $D_m$ and $D=\lim D_m$ be as in Proposition~\ref{prop:ac}. For a sibling $w'$ define the jointly measurable function $g_{w'}(z)=\lim_mM^{(w')}(P_m(z))/\pi(P_m(z))$ where the limit exists and is finite, and $g_{w'}(z)=0$ elsewhere. Lemma~\ref{lem:ratio} applies to $(M^{(w')},\pi)$: the null-atom condition holds because $\EE_\QQ[M^{(w')}(P)\mid\cG]=\pi_{Y_{w'}}(P)=0$ whenever $\pi(P)=0$, and there are countably many atoms and siblings. Hence $g_{w'}$ is a version of $dM^{(w')}_{ac}/d\pi$, and the ratio converges to it at $\pi$-a.e.\ point. Condition on $S_k$, $N_k$, the spine index, the displacement $b_{w'}$ of $w'$ and the subtree of $w'$; the remaining spine increments still have their original law, so $\xi$ has conditional law $\pi_{S_k}\sim\pi$, and the convergence holds at $z=\xi$, $\QQ$-almost surely, simultaneously for all siblings. (Conditioning on all of $\cG$ at this step would be wrong, since $\cG$ determines $\xi$.) By Lemma~\ref{lem:sib}(a) and Fatou's lemma for sums,
\[
D(\xi)\ge\sum_k\lambda^{-(k+1)}\sum_{w'}g_{w'}(\xi).
\]
Let $M'$ be the endpoint measure of a branching random walk from $e$ and let $g'(z)$ be the limit of $M'(P_m(z))/\pi(P_m(z))$ where the limit exists and is finite, $0$ elsewhere; $g'$ is jointly measurable and $g'=dM'_{ac}/d\pi$ $\pi$-a.e. Since $M^{(w')}=Y_{w'}M'^{(w')}$ for an independent copy $M'^{(w')}$, $g_{w'}(z)=K(Y_{w'},z)\,g'^{(w')}(Y_{w'}^{-1}z)$ for $\pi$-a.e.\ $z$, hence at $z=\xi$. For $w'=w'_k$ (the first non-spine child of $w_k$, on $\{N_k\ge2\}$), by \eqref{eq:cocycle} and \eqref{eq:Kbounds},
\[
\lambda^{-(k+1)}K(Y_{w'_k},\xi)=\lambda^{-1}e^{\cC_k}K(b_{w'_k},\zeta_k)\ge\lambda^{-1}c_\mu e^{\cC_k}.
\]

\emph{Contradiction.} Suppose that $\PP((\Mi)_{ac}\ne0)>0$. Then there is $c>0$ with $\int\Theta\,d\pi>0$, where $\Theta(z)=\PP(g'(z)\ge c)$, and hence $\pi\{\Theta\ge\eta_0\}>0$ for some $\eta_0>0$. Let $E=\{N_0\ge2,\ \Theta(b_{w'_0}^{-1}\zeta_0)\ge\eta_0\}$, an event in the coordinates $(\varsigma_k)$. Given $N_0\ge2$, $b_{w'_0}$ is independent of $\zeta_0\sim\pi$ and $b^{-1}\pi\sim\pi$, so $\QQ(E)>0$.

We use Atkinson's recurrence theorem \cite{atkinson_recurrence_1976} in the following form, which follows from \cite[Thm.~3 and Prop.~6]{schmidt_recurrence_2006} by applying conservativity of the skew product to $A\times(-\frac12,\frac12)$: if $T$ is an ergodic probability-preserving transformation of a standard space and $g\in L^1$ has $\int g=0$, then for every set $A$ of positive measure, almost every $x\in A$ has infinitely many $n$ with $T^nx\in A$ and $|\sum_{i<n}g(T^ix)|<1$. We apply it to the natural (two-sided) extension of the Bernoulli shift $\theta$, to $g=f_0-\log\lambda$ and to $A=E$; since $E$ and $f_0$ depend only on forward coordinates, almost every $\varsigma\in E$ has infinitely many $k$ with $\theta^k\varsigma\in E$ and $|\cC_k(\varsigma)|<1$. Let $j$ be the first entrance time into $E$, finite almost surely by ergodicity; removing the countably many shift-preimages of the exceptional subset of $E$, $\theta^j\varsigma$ is a good point, and the additivity $\cC_{j+k}(\varsigma)=\cC_j(\varsigma)+\cC_k(\theta^j\varsigma)$ gives infinitely many $k$ with $\theta^k\varsigma\in E$ and $\cC_k\ge\cC_j(\varsigma)-1$. The set $\mathcal K(\varsigma)$ of these times is $\cG$-measurable.

Conditionally on $\cG$, the relative subtrees of the $w'_k$ are independent ordinary copies and $Y_{w'_k}^{-1}\xi=b_{w'_k}^{-1}\zeta_k$ is frozen. Hence the events $\{g'^{(w'_k)}(b_{w'_k}^{-1}\zeta_k)\ge c\}$, $k\in\mathcal K$, are conditionally independent with probabilities $\Theta(b_{w'_k}^{-1}\zeta_k)\ge\eta_0$, and by the conditional Borel--Cantelli lemma infinitely many of them occur. Each contributes at least $\lambda^{-1}c_\mu e^{\cC_j-1}c>0$ to the lower bound for $D(\xi)$. Hence $D(\xi)=\infty$ $\QQ$-almost surely, i.e.\ $D=\infty$ $\Mi$-a.e., almost surely, and $\Mi\perp\pi$ almost surely by Lemma~\ref{lem:ratio}. This contradicts the assumption, so $(\Mi)_{ac}=0$ almost surely.
\end{proof}

\begin{remark}
(a) The lower bound for $D(\xi)$ by the sum over siblings holds on the probability-one event constructed in the proof; the contradiction hypothesis is what makes infinitely many of its terms bounded below. It is not a description of the density process. No central limit theorem or non-degeneracy of the variance of $f_0$ is needed: if $f_0-\log\lambda$ is a coboundary with bounded transfer function, $\cC_k$ stays bounded and the sum still diverges. (b) For $\log\lambda<h$ the same argument gives singularity ($\cC_k\to+\infty$); for $\log\lambda>h$, $\cC_k\to-\infty$ linearly and it gives nothing, in accordance with Proposition~\ref{prop:ac}. (c) At $\log\lambda=h$ Propositions~\ref{prop:lower} and \ref{prop:upper} give $\dim\mu_\infty=\dim\pi$, so singularity takes place at sub-exponential scales (for balls $B(\xi,a^{-m})$); the growth rate of $D_m$ is not known.
\end{remark}

\subsection{Conclusion}\label{sec:proof1:concl}

\begin{proof}[Proof of Theorem~\ref{thm:measure}]
(1) The lower bound on the local dimension is Proposition~\ref{prop:lower}. If $\log\lambda\le h$, the upper bound $\log\lambda/(\ell\log a)$ is Proposition~\ref{prop:upper}. If $\log\lambda>h$, then $\mu_\infty\ll\pi$ by Proposition~\ref{prop:ac}, and Lemma~\ref{lem:cube} (on the doubling space $(\dG,d_a)$) together with Lemma~\ref{lem:inputs}(c) gives $\limsup_{r\to0}\log\mu_\infty(B(\xi,r))/\log r\le h/(\ell\log a)$ for $\mu_\infty$-a.e.\ $\xi$.

(2) If $\log\lambda<h$, put $D_*=\log\lambda/(\ell\log a)<h/(\ell\log a)$. By (1), $A=\{\xi:\ldim_{\mu_\infty}(\xi)\le D_*\}$ has full $\mu_\infty$-measure, and $\dimH A\le D_*$ by the standard covering argument (valid in any metric space \cite{mattila_geometry_1995}). By Lemma~\ref{lem:inputs}(c) and the mass distribution principle, every Borel set of positive $\pi$-measure has Hausdorff dimension at least $h/(\ell\log a)$. Hence $\pi(A)=0$ and $\mu_\infty\perp\pi$. The case $\log\lambda=h$ is Proposition~\ref{prop:crit}.

(3) is Proposition~\ref{prop:ac}.
\end{proof}

\begin{remark}[The cap]\label{rem:correction}
The conjecture at the end of \cite[\S5]{geldbach_hyperbolic_2025} predicts, for branching random walks on hyperbolic groups and with its branching rate read as $\log\lambda$, $\dim\mu_\infty=\frac{\log\lambda}{\ell\log a}\wedge\dim\dG$. By Theorem~\ref{thm:measure} the cap is $\dim\pi=h/(\ell\log a)$ instead, which coincides with $\dim\dG=v/\log a$ exactly when $h=\ell v$. On hyperbolic groups that are not virtually free, $h<\ell v$ for every finitely supported admissible $\mu$ \cite[Thm.~1.5]{gouezel_entropy_2018}, so the two predictions differ for every $\lambda>e^h$. In $\HH^2$, where harmonic measure is equivalent to Lebesgue measure, the two caps agree, which explains why the conjecture fits the case treated in \cite{geldbach_hyperbolic_2025}.
\end{remark}

\section{The speed spectrum: proof of Theorem~\ref{thm:spectrum}(1) and Proposition~\ref{prop:duality}}\label{sec:proof3}

We first prove Theorem~\ref{thm:spectrum}(1), which holds without symmetry; part (2) is proved in Section~\ref{sec:lb}. It counts the particles of generation $k$ whose normalised distance from $e$ lies in a small window, using the exponential Chebyshev bound for $|S_k|/k$, and covers $\Lambda_s$ by their shadows (Lemma~\ref{lem:geom}). The rest of the section proves Proposition~\ref{prop:duality}. Under symmetry $\inf\psi=-\log R$, and the Green growth rate $\omega(z)$ is the root of $\psi(-t)=-\log z$, by the identity \eqref{eq:tonelli}; each statement about $f$ is then a statement about convex functions.

\subsection{The covering upper bound}\label{sec:proof3:upper}

\begin{proof}[Proof of Theorem~\ref{thm:spectrum}(1)]
Symmetry, $p_0=0$ and $\sum_kk^2p_k<\infty$ are not used; only $\lambda<\infty$ is. All random estimates below are made for countably many speed windows on one event, and the covering is deterministic given the counts; this gives simultaneity in $s$. \emph{Step 1 (counting).} Fix rationals $s'>0$ and $\eps\in(0,s'/4)$, let $\mathcal J=[s'-2\eps,s'+2\eps]$ and $\mathfrak N_k=\#\{|u|=k:|Y_u|/k\in\mathcal J\}$. By the many-to-one formula, $\EE \mathfrak N_k=\lambda^k\PP(|S_k|/k\in\mathcal J)$. For every finite $c<\inf_{\mathcal J}I$ there is $k_c$ with $\PP(|S_k|/k\in\mathcal J)\le e^{-ck}$ for $k\ge k_c$: for each $x\in\mathcal J$ pick $t_x$ with $t_xx-\psi(t_x)>c$; this persists in a neighbourhood of $x$, and the exponential Chebyshev inequality on a finite subcover of the compact set $\mathcal J$ gives the bound. Taking $c=\min(\inf_{\mathcal J}I,\log\lambda+3\eps)-\eps$ (the cap keeps $c$ finite and still forces $\mathfrak N_k=0$ in the empty case), Markov's inequality and Borel--Cantelli give, almost surely, $\mathfrak N_k\le e^{k(\log\lambda-c+\eps)}$ for all large $k$, simultaneously for all rational $(s',\eps)$.

\emph{Step 2 (covering).} Now let $s>0$ and choose a rational $s'=s'(s,\eps)$ with $|s-s'|<\eps$. For $k_0\in\NN$ let $\Lambda_s^{k_0}$ be the set of endpoints of rays $\bu$ with $|Y_{u_k}|/k\in[s-\eps,s+\eps]$ and $(Y_{u_k}|\Phi(\bu))\ge(s-2\eps)k$ for all $k\ge k_0$. By Lemma~\ref{lem:geom} (with $L=r_\mu$), $\Lambda_s\subseteq\bigcup_{k_0}\Lambda_s^{k_0}$. For $k\ge k_0$,
\[
\Lambda_s^{k_0}\subseteq\bigcup\big\{U(Y_u,(s-2\eps)k):|u|=k,\ |Y_u|/k\in\mathcal J\big\},
\]
a cover by $\mathfrak N_k$ sets of diameter at most $C_a'a^{-(s-2\eps)k}$. If $I(s)>\log\lambda$, choose $\eps$ by lower semicontinuity of $I$ with $\inf_{\mathcal J}I>\log\lambda+2\eps$; then $\mathfrak N_k<1$, i.e.\ $\mathfrak N_k=0$, for large $k$, and $\Lambda_s^{k_0}=\emptyset$ for all $k_0$. Otherwise the $\gamma$-dimensional Hausdorff pre-measure of $\Lambda_s^{k_0}$ at scale $C_a'a^{-(s-2\eps)k}$ is at most $\mathfrak N_k(C_a'a^{-(s-2\eps)k})^\gamma\to0$ for every $\gamma>(\log\lambda-\inf_{\mathcal J}I+2\eps)/((s-2\eps)\log a)$. The same estimate applies to the Borel set $G_{s,\eps}=\bigcup_{k_0}\bigcap_{k\ge k_0}\bigcup\{U(Y_u,(s-2\eps)k):|u|=k,\ |Y_u|/k\in\mathcal J\}$, which contains $\Lambda_s$. By countable stability over $k_0$, and letting $\eps\downarrow0$ (lower semicontinuity gives $\inf_{\mathcal J}I\to I(s)$), $\dimH\Lambda_s\le f(s)/\log a$; more precisely, $\Lambda_s$ is contained in the Borel set $\bigcap_\eps G_{s,\eps}$ ($\eps$ rational), whose Hausdorff dimension is at most $f(s)/\log a$. Since all random estimates were made for countably many $(s',\eps)$ on one event, the bound holds for all $s>0$ simultaneously.
\end{proof}

\subsection{The Green growth rate and the duality}\label{sec:proof3:omega}

We compute $I(0)$, which uses symmetry, then study $\omega$ and derive the Legendre identities of Proposition~\ref{prop:duality}.

\begin{lem}[Value at zero]\label{lem:I0}
If $\mu$ is symmetric, then $\psi(t)\ge-\log R$ for all $t$ and $\psi(t)\to-\log R$ as $t\to-\infty$. Hence $I(0)=-\inf\psi=\log R$.
\end{lem}

\begin{proof}
Lower bound: $\EE e^{t|S_n|}\ge e^{-|t|r_\mu}\PP(|S_n|\le r_\mu)\ge e^{-|t|r_\mu}P^{2\lfloor n/2\rfloor}(e,e)$ (for odd $n$ one more step stays in the ball of radius $r_\mu$), and $P^{2j}(e,e)^{1/(2j)}\to\rho$. Upper bound for $t<0$ and $\eps>0$: by $P^n(e,x)\le\rho^n$, $\EE e^{t|S_n|}\le\PP(|S_n|\le\eps n)+e^{t\eps n}\le\#B(\eps n)\rho^n+e^{t\eps n}$, so $\psi(t)\le\max(\eps v-\log R,\,t\eps)$. Let $t\to-\infty$ and then $\eps\to0$.
\end{proof}

For $0<z<R$ let $\Sigma_n(z)=\sum_{|x|=n}G_z(e,x)$ and let $\omega(z)$ be the exponential growth rate $\limsup_n\frac1n\log\Sigma_n(z)$, i.e.\ the abscissa of convergence of $\sum_ne^{-tn}\Sigma_n(z)$.

\begin{lem}[Green growth rate]\label{lem:omega}
Let $\mu$ be symmetric. For $0<z<R$, $\omega(z)$ is the unique solution $t$ of $\psi(-t)=-\log z$. The function $\omega$ is finite, continuous and strictly increasing on $(0,R)$, $\omega(0+)=-\infty$, $\omega(R)\le v$, $u\mapsto\omega(e^u)$ is convex, $\omega(1)=0$, and $\omega$ is differentiable at $1$ with $\omega'(1)=1/\ell$. Moreover $\psi(t)=-\log R$ for $t\le-\omega(R)$.
\end{lem}

\begin{proof}
By \eqref{eq:tonelli} below, $\omega(z)$ is the abscissa of convergence of $\sum_kz^k\EE e^{-t|S_k|}$, that is, the root of $\psi(-t)=-\log z$; the rest is bookkeeping on the convex function $\psi$. First, $\omega(z)$ is finite: $\Sigma_n(z)\le G_z(e,e)\#\{|x|=n\}$, since $G_z(e,x)\le G_z(e,e)$ for symmetric $\mu$ (Cauchy--Schwarz for the positive operator $(1-zP)^{-1}$), and $\Sigma_n(z)\ge\min(1,z\mu_{\min})^{L_0n}$, where each generator in $\cS$ is reached along a fixed path of length at most $L_0$ in $\supp\mu$. By Tonelli, for $t\in\RR$,
\begin{equation}\label{eq:tonelli}
\sum_{n\ge0}e^{-tn}\Sigma_n(z)=\sum_xG_z(e,x)e^{-t|x|}=\sum_{k\ge0}z^k\,\EE e^{-t|S_k|}.
\end{equation}
The left side converges for $t>\omega(z)$ and diverges for $t<\omega(z)$. The $k$-th term on the right is $\exp\{k(\log z+\psi(-t))+o(k)\}$, so the right side converges if $\psi(-t)<-\log z$ and diverges if $\psi(-t)>-\log z$. The function $t\mapsto\psi(-t)$ is continuous and nonincreasing, tends to $+\infty$ as $t\to-\infty$ (as $\psi(t)\ge t\ell$) and to $-\log R<-\log z$ as $t\to+\infty$ (Lemma~\ref{lem:I0}), and it is strictly decreasing on $\{\psi(-t)>-\log R\}$: a convex nondecreasing function that is constant, equal to $c$, on an interval $[t_1,t_2]$ is at most $c$ on $(-\infty,t_2]$ by monotonicity and at least $c$ there by convexity, so $c=\inf\psi=-\log R$. Hence there is a unique $t_0$ with $\psi(-t_0)=-\log z$, the right side of \eqref{eq:tonelli} converges for $t>t_0$ and diverges for $t<t_0$, and $\omega(z)=t_0$.

So $\omega(z)=-\psi^{-1}(-\log z)$, where $\psi^{-1}$ is the inverse of the continuous strictly increasing map $\psi:(-\omega(R),\infty)\to(-\log R,\infty)$; thus $\omega$ is continuous and strictly increasing, and $u\mapsto\omega(e^u)=-\psi^{-1}(-u)$ is convex because $\psi^{-1}$ is concave and increasing. Also $\omega(0+)=-\infty$ since $\psi(+\infty)=+\infty$, $\omega(R)\le v$ by the first bound, and $\omega(1)=0$ since $\psi(0)=0$. Since $\psi'(0)=\ell>0$ (Lemma~\ref{lem:psi}), the inverse function rule for monotone functions gives $\omega'(1)=1/\ell$. Finally, $\psi$ is nondecreasing, $\psi\ge-\log R$, and $\psi(-\omega(R))=\lim_{z\uparrow R}(-\log z)=-\log R$ by continuity, so $\psi=-\log R$ on $(-\infty,-\omega(R)]$.
\end{proof}

For $1\le z<R$ the $\limsup$ defining $\omega(z)$ is a limit, by supermultiplicativity and Fekete's lemma (Proposition~\ref{prop:ls:super}(a), after \cite[Lemma~3.2]{dussaule_branching_2025}); Lemma~\ref{lem:omega} does not need this.

\needspace{14\baselineskip}
\begin{prop}\label{prop:backbone}
Let $\mu$ be symmetric.
\begin{enumerate}[label=(\alph*)]
\item For $s\ge0$, $I(s)=\sup_{0<z\le R}(\log z-s\omega(z))$, and for $s>0$, $f(s)=\inf_{0<z\le R}\big(\omega(z)+\log(\lambda/z)/s\big)$.
\item If $1<\lambda<R$, then $\sup_{s>0}f(s)=\omega(\lambda)$, attained at every $s$ in the subdifferential $\partial\psi(-\omega(\lambda))\subseteq(0,\infty)$. If $\lambda=R$, then $f$ is nonincreasing and $\sup_{s>0}f(s)=\lim_{s\downarrow0}f(s)=\omega(R)$.
\item $f$ is quasi-concave on $(0,\infty)$, and $u\mapsto f(1/u)$ is concave.
\item If $\omega$ is differentiable at $z\in(0,R)$ and $s(z):=1/(z\omega'(z))$, then $I(s(z))=\log z-s(z)\omega(z)$ and $f(s(z))=\omega(z)+z\omega'(z)\log(\lambda/z)$.
\end{enumerate}
\end{prop}

\begin{proof}
(a) For $s\ge0$, $I(s)=\max\{\sup_{t>-\omega(R)}(ts-\psi(t)),\ \sup_{t\le-\omega(R)}(ts+\log R)\}$. In the first supremum substitute $t=-\omega(z)$, $z\in(0,R)$, so that $\psi(t)=-\log z$; the second equals $\log R-s\omega(R)$, attained at $t=-\omega(R)$ because $s\ge0$. Together this is $\sup_{0<z\le R}(\log z-s\omega(z))$. The formula for $f$ follows.

(b) Taking $z=\lambda$ in (a) gives $f\le\omega(\lambda)$. For $\lambda<R$ let $t_0=-\omega(\lambda)$, so $\psi(t_0)=-\log\lambda$, and let $s_0\in\partial\psi(t_0)$. Then $I(s_0)=t_0s_0-\psi(t_0)$, i.e.\ $f(s_0)=\omega(\lambda)$, provided $s_0>0$; and $s_0=0$ would make $t_0$ a global minimiser of $\psi$, contradicting $\psi(t_0)=-\log\lambda>-\log R$. For $\lambda=R$, each function $s\mapsto\omega(z)+\log(R/z)/s$ is nonincreasing, hence so is $f$, and $f\le\omega(R)$. For $1<z<R$, the spectrum $f_z$ with $\lambda$ replaced by $z$ satisfies $f\ge f_z$ and $\sup f_z=\omega(z)$; let $z\uparrow R$.

(c) $\{s>0:f(s)\ge c\}=\{s>0:I(s)+cs\le\log\lambda\}$ is convex. Moreover $f(1/u)=u\log\lambda-uI(1/u)$, and $u\mapsto uI(1/u)$ is the perspective of the convex function $I$, hence convex.

(d) Differentiating $\psi(-\omega(z))=-\log z$ shows that $\psi$ is differentiable at $-\omega(z)$ with $\psi'(-\omega(z))=s(z)$ (here $\omega'(z)>0$, since $\psi$ is $r_\mu$-Lipschitz, which gives $z\omega'(z)\ge1/r_\mu$). At a point of differentiability the supremum defining $\psi^*(s(z))$ is attained at $t=-\omega(z)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:duality}]
$I(0)=\log R$ is Lemma~\ref{lem:I0} and $I(\ell)=0$ is Lemma~\ref{lem:psi}; the properties of $\omega$ are Lemma~\ref{lem:omega}; the dualities and $\sup f=\omega(\lambda)$ are Proposition~\ref{prop:backbone}(a),(b).
\end{proof}

\begin{remark}\label{rem:nonamenable}
Lemmas~\ref{lem:I0}, \ref{lem:omega} and Proposition~\ref{prop:backbone}(a)--(c) use only that $\Gamma$ is finitely generated and non-amenable and that $\mu$ is symmetric, admissible and finitely supported (with $I$ defined as $\psi^*$ and $v$ the growth rate of balls, so that $\#\{x:|x|=n\}\le\#B(n)$; note $\ell>0$ since $\rho<1$), apart from $\omega'(1)=1/\ell$, which uses differentiability of $\psi$ at $0$. Differentiability of $\omega$ on $(0,R)$, and hence the parametrisation in (d), is not known on general hyperbolic groups; for simple random walk on $\FF_d$ it follows from the explicit formula for $\omega$ in Section~\ref{sec:example:free}.
\end{remark}

\section{Lower bound for the speed spectrum: proof of Theorem~\ref{thm:spectrum}(2)}\label{sec:lb}

Throughout this section $\mu$ is symmetric and $1<\lambda\le R$.

\emph{Strategy.} We build, inside the branching random walk, a branching process whose individuals are particles that follow, block after block, paths realising the large deviation lower bound $\PP(|S_n|\approx sn)\ge e^{-n(I(s)+o(1))}$. At the start and at the end of each block the walk performs one of three fixed long loxodromic words, chosen so that the block displacements are aligned; then the block endpoints form a quasi-geodesic chain, and every ray of the embedded process has speed exactly $s$ if the block lengths grow slowly (Sections~\ref{sec:lb:geom}--\ref{sec:lb:emb}). The embedded process is a supercritical branching process in varying environment, and its martingale limit defines a measure on $\Lambda_s$. Its local dimension is bounded below by a first moment over pairs of rays (Proposition~\ref{prop:lb:twopoint}): two rays with close endpoints must pass, at a common earlier time, through one of polynomially many sites near a geodesic, and the expected number of embedded descendants, after $t$ steps, of a particle that sit at a prescribed site is at most $\lambda^t\rho^t\le1$. Apart from a padding convenience in Lemma~\ref{lem:lb:schottky}, this is the only place where symmetry and $\lambda\le R$ enter. We do use a crude second moment, $\EE\mathfrak X^2\le C\lambda^{2\bar n}$ for the number $\mathfrak X$ of good children, whose exponential loss is absorbed because the block lengths grow slowly; no sharp second moment, Ancona inequality or local limit theorem is needed.

\subsection{Geometric preliminaries}\label{sec:lb:geom}

For $x,y,w\in\Gamma$ put $(x|y)_w=(w^{-1}x|w^{-1}y)$; then $(x|z)_w\ge\min\{(x|y)_w,(y|z)_w\}-\Delta'$ for all $x,y,z,w\in\Gamma$, and $(a|b)_c+(c|b)_a=d(a,c)$. For boundary points we use the convention $(x|\eta)=\sup\liminf_n(x_n|y_n)$ over sequences $x_n\to x$, $y_n\to\eta$ (a diagonal variant of \cite[III.H.3.15]{bridson_metric_1999}, which uses $\liminf_{i,j}$; the constants below are unaffected), and enlarge $\Delta'$ so that the four-point inequality of Section~\ref{sec:prelim:geom} holds on $\bG$ with this constant \cite[III.H.3.17]{bridson_metric_1999}. Enlarging $\Delta'$ is harmless for Sections~\ref{sec:prelim}--\ref{sec:proof3}. In particular $(x|\eta)\ge\liminf_n(x|y_n)$ whenever $y_n\to\eta$, and $(g\xi|g\eta)\ge(\xi|\eta)-|g|$ for $g\in\Gamma$; applied to $g$ and $g^{-1}$ this shows that left multiplication by $g$ is bi-Lipschitz on $(\dG,d_a)$, with constant $C_a^2a^{|g|}$. A sequence $(y_n)$ in $\Gamma$ converges to a point of $\dG$ iff $(y_n|y_m)\to\infty$, and two such sequences have the same limit iff $(y_n|y'_m)\to\infty$. A loxodromic $\tau\in\Gamma$ has fixed points $\tau^+\ne\tau^-$ with $\tau^{\pm M}\to\tau^\pm$ and $|\tau^M|\to\infty$ as $M\to\infty$, and $\tau^M\zeta\to\tau^+$ for $\zeta\ne\tau^-$. A non-elementary hyperbolic group contains two loxodromics $\tau,\tau'$ with $\{\tau^\pm\}\cap\{\tau'^\pm\}=\emptyset$: see the proof of \cite[Ch.~8, Thm.~37]{ghys_sur_1990}, as used in \cite[proof of Lemma~2.4]{gouezel_local_2014}; this is also the form of non-elementarity assumed in \cite{boulanger_large_2023} and \cite[\S1]{gouezel_exponential_2022}.

\begin{lem}[A Schottky triple]\label{lem:lb:schottky}
There is $C_S<\infty$ such that for every $L>0$ there are $\sigma_1,\sigma_2,\sigma_3\in\Gamma$ and an even $m_0\ge2$ with: (a) $|\sigma_i|\ge L$; (b) for every $y\in\Gamma$, at most one $i$ has $(y|\sigma_i)>C_S$, and at most one $i$ has $(y|\sigma_i^{-1})>C_S$; (c) $c_S:=\min_i\mu^{*m_0}(\sigma_i)>0$.
\end{lem}

\begin{proof}
Let $\tau_1=\tau$, $\tau_2=\tau'$, $\tau_3=\tau^K\tau'\tau^{-K}$, with fixed points $\tau^K\tau'^\pm$. As $\tau^K$ fixes $\tau^\pm$ and $\tau'^\pm\ne\tau^\pm$, $\tau^K\tau'^\pm\notin\{\tau^\pm\}$; as $\tau^K\tau'^\pm\to\tau^+\notin\{\tau'^\pm\}$, for $K$ large $\tau^K\tau'^\pm\notin\{\tau'^\pm\}$. So the $\tau_i^+$ are pairwise distinct, and so are the $\tau_i^-$. We claim $A':=\max_{i\ne j}\sup_{M,M'\ge1}\max\{(\tau_i^M|\tau_j^{M'}),(\tau_i^{-M}|\tau_j^{-M'})\}<\infty$. Otherwise, say, $(\tau_i^{M_k}|\tau_j^{M'_k})\to\infty$ for some $i\ne j$; as $(x|y)\le\min(|x|,|y|)$, $M_k,M'_k\to\infty$, so $x_k=\tau_i^{M_k}\to\tau_i^+$, $y_k=\tau_j^{M'_k}\to\tau_j^+$, and $(x_k|y_m)\ge\min\{(x_k|y_k),(y_k|y_m)\}-\Delta'\to\infty$, whence $\tau_i^+=\tau_j^+$, a contradiction. Put $C_S=A'+\Delta'$. Choose $e_i\ge1$ with $\tau_i\in\supp\mu^{*e_i}$ (admissibility) and an even $M$ with $|\tau_i^M|\ge L$, and let $\sigma_i=\tau_i^M$. If $(y|\sigma_i),(y|\sigma_j)>C_S$ with $i\ne j$, then $(\sigma_i|\sigma_j)>A'$, which is impossible; the same for $\sigma_i^{-1}=\tau_i^{-M}$. Finally $\sigma_i\in\supp\mu^{*Me_i}$ with $Me_i$ even, and $e\in\supp\mu^{*2}$ by symmetry (this padding is the only use of symmetry here), so $\sigma_i\in\supp\mu^{*m_0}$ for $m_0=\max_iMe_i$, and $c_S>0$. The same ping-pong construction, with many elements, is Gou\"ezel's \cite[Prop.~3.12]{gouezel_exponential_2022}.
\end{proof}

\begin{lem}[Aligned chains]\label{lem:lb:chain}
Let $C\ge0$, $n\ge2$ and $y_0,\dots,y_n\in\Gamma$ with $(y_{i-1}|y_{i+1})_{y_i}\le C$ for $1\le i\le n-1$ and $d(y_i,y_{i+1})>2C+3\Delta'$ for $1\le i\le n-2$. Then (i) $(y_0|y_n)_{y_1}\le C+\Delta'$; (ii) $d(y_0,y_n)\ge\sum_{i=1}^nd(y_{i-1},y_i)-2(n-1)(C+\Delta')$; (iii) $(y_0|y_n)_{y_k}\le C+2\Delta'$ for $1\le k\le n-1$. If $(y_i)_{i\ge0}$ is infinite, $y_0=e$, and the hypotheses hold for every $n$, then $y_n\to\eta\in\dG$ and $(y_k|\eta)\ge|y_k|-C-2\Delta'$ for all $k$.
\end{lem}

\begin{proof}
(i),(ii) by induction on $n$; $n=2$ is the hypothesis and $d(y_0,y_2)=d(y_0,y_1)+d(y_1,y_2)-2(y_0|y_2)_{y_1}$. For $n\ge3$ the chain $y_1,\dots,y_n$ gives $(y_1|y_n)_{y_2}\le C+\Delta'$, so $(y_2|y_n)_{y_1}=d(y_1,y_2)-(y_1|y_n)_{y_2}>C+2\Delta'$. Since $C\ge(y_0|y_2)_{y_1}\ge\min\{(y_0|y_n)_{y_1},(y_n|y_2)_{y_1}\}-\Delta'$, the minimum is $(y_0|y_n)_{y_1}\le C+\Delta'$, and $d(y_0,y_n)=d(y_0,y_1)+d(y_1,y_n)-2(y_0|y_n)_{y_1}$ gives (ii). (iii) For $k=n-1$ apply (i) to the reversed chain. For $1\le k\le n-2$, (i) for $y_{k+1},y_k,\dots,y_0$ gives $(y_0|y_{k+1})_{y_k}\le C+\Delta'$, and (i) for $y_k,\dots,y_n$ gives $(y_k|y_n)_{y_{k+1}}\le C+\Delta'$, hence $(y_{k+1}|y_n)_{y_k}=d(y_k,y_{k+1})-(y_k|y_n)_{y_{k+1}}>C+2\Delta'$; the four-point inequality at $y_k$ gives $(y_0|y_n)_{y_k}\le C+2\Delta'$. For the infinite chain, (iii) gives $(y_k|y_n)=|y_k|-(e|y_n)_{y_k}\ge|y_k|-C-2\Delta'$ for $n>k$, and (ii) gives $|y_n|\ge(n-2)\Delta'-2(C+\Delta')\to\infty$ (we take $\Delta'\ge1$); so $y_n\to\eta$ and $(y_k|\eta)\ge\liminf_n(y_k|y_n)$.
\end{proof}

Chains of this kind are Gou\"ezel's $(C,D)$-chains \cite[Def.~3.6, Lemmas~3.7 and 3.8]{gouezel_exponential_2022}, where Schottky sets with a small proportion of badly aligned elements are also constructed \cite[Def.~3.11, Prop.~3.12]{gouezel_exponential_2022}; see also \cite[Lemma~2.4]{gouezel_local_2014} (numbering of arXiv:1209.3217v1) and the Schottky sets of \cite{boulanger_large_2023}.

\begin{lem}[Points aligned with a boundary point]\label{lem:lb:count}
Let $\xi\in\dG$, $c\ge0$ and $0\le r_-\le r_+$. Then $\#\{z\in\Gamma:r_-\le|z|\le r_+,\ (z|\xi)\ge|z|-c\}\le\beta_c(r_+-r_-+1)$, with $\beta_c=\#\{x:|x|\le2c+2\Delta'\}$.
\end{lem}

\begin{proof}
For two such points with $|z|=|z'|=r$, $(z|z')\ge r-c-\Delta'$, so $d(z,z')=2r-2(z|z')\le2c+2\Delta'$.
\end{proof}

\subsection{Aligned blocks}\label{sec:lb:blocks}

Fix $C_S$ from Lemma~\ref{lem:lb:schottky}, apply the lemma with $L>2C_S+3\Delta'$, and put $|\sigma|_{\max}=\max_i|\sigma_i|$ and $C_1=C_S+2\Delta'$.

\begin{definition}[Schedules and good blocks]\label{def:lb:block}
A \emph{schedule} is a sequence $(s_k,\theta_k,n_k)_{k\ge1}$ with $s_k>0$, $0<\theta_k<s_k/2$, $n_k\in\NN$ and $(s_k-\theta_k)n_k>2C_S+3\Delta'$. Put $\bar n_k=n_k+2m_0$, $t_0=0$ and $t_k=\bar n_1+\dots+\bar n_k$. Given indices $\mathsf a(k)\in\{1,2,3\}$, the \emph{good event} $\cB_k$ for a sequence $(x_1,\dots,x_{\bar n_k})$ of elements of $\supp\mu$ is: with $g=x_{m_0+1}\cdots x_{m_0+n_k}$, (i) $x_1\cdots x_{m_0}=\sigma_{\mathsf a(k)}$; (ii) $||g|-s_kn_k|<\theta_kn_k$ and $(\sigma_{\mathsf a(k)}^{-1}|g)\le C_S$; (iii) $x_{m_0+n_k+1}\cdots x_{\bar n_k}=\sigma_{\mathsf b(k,g)}$, where $\mathsf b(k,g)$ is the smallest $b$ with $(g^{-1}|\sigma_b)\le C_S$ and $(\sigma_b^{-1}|\sigma_{\mathsf a(k+1)})\le C_S$.
\end{definition}

By Lemma~\ref{lem:lb:schottky}(b) at most one $b$ violates each of the two conditions in (iii), so $\mathsf b(k,g)$ exists. $\cB_k$ depends only on the increments of the block. Let $\varpi_k=\PP((X_1,\dots,X_{\bar n_k})\in\cB_k)$.

\begin{lem}[Block probabilities]\label{lem:lb:blockprob}
The indices $\mathsf a(k)$ can be chosen, depending only on $(s_k,\theta_k,n_k)$, so that $\varpi_k\ge\frac23c_S^2\,\PP(||S_{n_k}|-s_kn_k|<\theta_kn_k)$. Hence for all $s'>0$, $\theta\in(0,s'/2)$ and $\kappa>0$ there is $n^*(s',\theta,\kappa)$ with $\varpi_k\ge e^{-n_k(I(s_k)+\kappa)}$ whenever $(s_k,\theta_k)=(s',\theta)$ and $n_k\ge n^*$.
\end{lem}

\begin{proof}
Let $E=\{||S_n|-s_kn|<\theta_kn\}$, $n=n_k$. For each $g$ at most one $i$ has $(g|\sigma_i^{-1})>C_S$, so $\sum_i\PP(E,(\sigma_i^{-1}|S_n)\le C_S)\ge2\PP(E)$; let $\mathsf a(k)$ attain the maximum. By independence of the three groups of increments, $\varpi_k\ge\mu^{*m_0}(\sigma_{\mathsf a(k)})\cdot\frac23\PP(E)\cdot\min_b\mu^{*m_0}(\sigma_b)\ge\frac23c_S^2\PP(E)$. The second claim follows, after taking $n^*$ so large that also $\log(\frac23c_S^2)\ge-n^*\kappa/2$ and $\PP(E)\ge e^{-n(I(s')+\kappa/2)}$ for $n\ge n^*$, from the large deviation lower bound of Boulanger, Mathieu, Sert and Sisto \cite[Thm.~1.1]{boulanger_large_2023} (with the identification $I=\psi^*$ of \cite[Lemma~C.2]{boulanger_large_2023}, Lemma~\ref{lem:inputs}(d)) for the open set $(s'-\theta,s'+\theta)$: $\liminf_n\frac1n\log\PP(E)\ge-\inf_{(s'-\theta,s'+\theta)}I\ge-I(s')$.
\end{proof}

\begin{lem}[Concatenation]\label{lem:lb:concat}
Let $x_1,x_2,\dots\in\supp\mu$ be such that each block $(x_{t_{k-1}+1},\dots,x_{t_k})$ lies in $\cB_k$, and let $q_t=x_1\cdots x_t$, $\bar q_k=q_{t_k}$. Then $\bar q_k\to\eta\in\dG$ and, for all $k\ge1$: (a) $D_k\le|\bar q_k|\le U_k$, where $D_k=\sum_{i\le k}(s_i-\theta_i)n_i-6k(C_S+\Delta')$ and $U_k=\sum_{i\le k}((s_i+\theta_i)n_i+2|\sigma|_{\max})$; (b) $(\bar q_k|\eta)\ge|\bar q_k|-C_1$, and $(\bar q_k|\bar q_m)\ge|\bar q_k|-C_1$ for $m>k$; (c) $d(q_t,\bar q_k)\le r_\mu\bar n_{k+1}$ for $t_k\le t\le t_{k+1}$. If $D_k-r_\mu\bar n_{k+1}\to\infty$, then also $q_t\to\eta$.
\end{lem}

\begin{proof}
Let $g_k$ be the middle displacement of block $k$, $\alpha_k=\sigma_{\mathsf a(k)}$, $\beta_k=\sigma_{\mathsf b(k,g_k)}$, so $\bar q_k=\bar q_{k-1}\alpha_kg_k\beta_k$, and consider the chain $y_0=e$, $y_{3k-2}=\bar q_{k-1}\alpha_k$, $y_{3k-1}=\bar q_{k-1}\alpha_kg_k$, $y_{3k}=\bar q_k$. Its corner products are $(\alpha_k^{-1}|g_k)$, $(g_k^{-1}|\beta_k)$ and $(\beta_k^{-1}|\alpha_{k+1})$, all at most $C_S$, and its segments have length $>2C_S+3\Delta'$. Lemma~\ref{lem:lb:chain} gives (b) and the lower bound in (a) ($3k$ segments); the upper bound is the triangle inequality, and (c) holds as $|x_i|\le r_\mu$. For the last claim, $(q_t|\bar q_k)\ge|\bar q_k|-d(q_t,\bar q_k)\ge D_k-r_\mu\bar n_{k+1}$ for $t_k\le t\le t_{k+1}$, hence $(q_t|\eta)\ge\min\{(q_t|\bar q_k),(\bar q_k|\eta)\}-\Delta'\ge D_k-r_\mu\bar n_{k+1}-C_1-\Delta'$, which tends to infinity; so $(q_t)$ converges to $\eta$, the limit of $(\bar q_k)$.
\end{proof}

\subsection{The embedded branching process}\label{sec:lb:emb}

Fix a schedule and indices $\mathsf a(k)$ as in Lemma~\ref{lem:lb:blockprob}. Let $\cT^*_0=\{\varnothing\}$ and, for $k\ge1$, let $\cT^*_k$ be the set of particles $w$ of generation $t_k$ whose ancestor of generation $t_{k-1}$ lies in $\cT^*_{k-1}$ and whose ancestral increments between generations $t_{k-1}$ and $t_k$ form a sequence in $\cB_k$; these are the \emph{children} of that ancestor, and $\mathfrak X_{w'}$ denotes the number of children of $w'$. Particles at the same site are distinct individuals.

\begin{lem}[Branching structure]\label{lem:lb:branching}
(a) Conditionally on $\cF_{t_k}$, the families of children of the $w'\in\cT^*_k$, with their relabelled subtrees and relative positions $Y_{w'}^{-1}Y_v$, are i.i.d., with the law of the family of the root for the schedule shifted by $k$. In particular the $\mathfrak X_{w'}$ are i.i.d.\ copies of $\mathfrak X^{(k+1)}$, the number of particles of generation $\bar n_{k+1}$ whose ancestral increments lie in $\cB_{k+1}$.
(b) $M^*_{k+1}:=\EE\mathfrak X^{(k+1)}=\lambda^{\bar n_{k+1}}\varpi_{k+1}$ and $\EE(\mathfrak X^{(k+1)})^2\le C_\lambda\lambda^{2\bar n_{k+1}}$, with $C_\lambda=1+\mathrm{Var}(p)/(\lambda(\lambda-1))$.
(c) For $l\ge k$, $w'\in\cT^*_k$ and $A\subseteq\Gamma$, $\EE[\#\{w\in\cT^*_l:w\succeq w',\ Y_w\in A\}\mid\cF_{t_k}]\le(\lambda\rho)^{t_l-t_k}\,\#A\le\#A$.
\end{lem}

\begin{proof}
(a) is the branching property: given $\cF_{t_k}$, the subtrees of the particles of generation $t_k$ are independent branching random walks, and membership in $\cT^*_{k+1}$ depends only on relative increments. (b) The many-to-one formula $\EE\sum_{|u|=t}F(\text{increments along }u)=\lambda^t\EE F(X_1,\dots,X_t)$ gives the mean. For the second moment, $\mathfrak X^{(k+1)}\le Z_{\bar n_{k+1}}$ and $\EE Z_N^2=\lambda^{2N}+\mathrm{Var}(p)\lambda^{N-1}(\lambda^N-1)/(\lambda-1)$. (c) Many-to-one over generations $t_k$ to $t_l$, dropping the block constraints, gives at most $\lambda^{t_l-t_k}\sum_{z\in A}P^{t_l-t_k}(Y_{w'},z)$, and $P^n(x,y)\le\rho^n$ for symmetric $\mu$ (Section~\ref{sec:prelim:rw}); finally $\lambda\rho\le1$.
\end{proof}

Put $\Pi_0=1$, $\Pi_k=M^*_1\cdots M^*_k$, $\Pi_{(l,k]}=\Pi_k/\Pi_l$, and $V_l=\sum_{k>l}\EE(\mathfrak X^{(k)})^2/((M^*_k)^2\Pi_{(l,k-1]})$; we assume $M^*_k>0$ for all $k$.

\begin{lem}[Martingale limits]\label{lem:lb:L2}
If $V_0<\infty$, then $V_l\le\Pi_lV_0<\infty$ for all $l$, and for $w\in\cT^*_l$ the normalised numbers of descendants $\Pi_{(l,k]}^{-1}\#\{v\in\cT^*_k:v\succeq w\}$ converge a.s.\ and in $L^2$ to $W^*_w$, with $\EE[W^*_w\mid\cF_{t_l}]=1$, $\EE[(W^*_w)^2\mid\cF_{t_l}]\le1+V_l$ and $W^*_w=(M^*_{l+1})^{-1}\sum_vW^*_v$ over the children $v$ of $w$. In particular $W^*:=W^*_\varnothing$ satisfies $\EE W^*=1$, $\EE(W^*)^2\le1+V_0$ and, by the Cauchy--Schwarz inequality, $\PP(W^*>0)\ge1/\EE(W^*)^2>0$.
\end{lem}

\begin{proof}
By Lemma~\ref{lem:lb:branching}(a) these are martingales; the conditional variance of the $k$-th increment given $\cF_{t_l}$ is $\mathrm{Var}(\mathfrak X^{(k)})/((M^*_k)^2\Pi_{(l,k-1]})$. Sum over $k$; the identity passes to the limit since there are finitely many children.
\end{proof}

\begin{definition}[Admissible schedules]\label{def:lb:adm}
Let $s>0$ with $I(s)\le\log\lambda$. A schedule is \emph{admissible for $s$} if (S1) $s_k\to s$, $\theta_k\to0$ and $I(s_k)<\log\lambda$; (S2) $n_k$ is nondecreasing, $n_k\to\infty$ and $\bar n_{k+1}/t_k\to0$; (S3) $\varpi_k\ge e^{-n_k(I(s_k)+\kappa_k)}$ with $\kappa_k\to0$, $\kappa_k\le\frac14(\log\lambda-I(s_k))$, and $M^*_k\ge e$; (S4) $V_0<\infty$. It is \emph{strongly admissible} if moreover $s_k=s$ for all $k$ and $V_l\le e^{o(t_l)}$.
\end{definition}

\begin{lem}[Admissible schedules exist]\label{lem:lb:schedule}
Let $s>0$. If $I(s)\le\log\lambda$, there is an admissible schedule for $s$; if $I(s)<\log\lambda$, there is a strongly admissible one.
\end{lem}

\begin{proof}
If $I(s)<\log\lambda$ let $s^{(q)}=s$. If $I(s)=\log\lambda$, then $s\ne\ell$, and by convexity $I<\log\lambda$ strictly between $\ell$ and $s$; choose such $s^{(q)}\to s$. Let $\gamma_q=\log\lambda-I(s^{(q)})>0$, $\theta^{(q)}=\min(1/q,s^{(q)}/3)$, $\kappa^{(q)}=\min(1/q,\gamma_q/4)$, and let $n^{(q)}$ be nondecreasing in $q$ with $n^{(q)}\ge\max\{q,4m_0,n^*(s^{(q)},\theta^{(q)},\kappa^{(q)})\}$, $(s^{(q)}-\theta^{(q)})n^{(q)}>2C_S+3\Delta'$ and $\frac34\gamma_qn^{(q)}\ge1$. Stage $q$ consists of $K_q$ consecutive blocks with parameters $(s^{(q)},\theta^{(q)},n^{(q)})$; write $\bar n^{(q)}=n^{(q)}+2m_0$. For a block $k$ of stage $q$, $\log M^*_k\ge n_k(\log\lambda-I(s_k)-\kappa_k)\ge\frac34\gamma_qn^{(q)}\ge1$, and $\EE(\mathfrak X^{(k)})^2/(M^*_k)^2\le C_\lambda\varpi_k^{-2}\le C_\lambda e^{c_2\bar n^{(q)}}$ with $c_2=2(\log\lambda+1)$. Choose $K_q\ge(q+c_2)\bar n^{(q+1)}+q+1$. Then $\bar n_{k+1}/t_k\le1/q$ for $k$ in stage $q+1$ or at the end of stage $q$, which gives (S2). If $k$ is the $i$-th block of stage $q\ge2$, then $\log\Pi_{k-1}\ge K_{q-1}+i-1\ge c_2\bar n^{(q)}+q+i-1$, so stage $q$ contributes at most $2C_\lambda e^{-q}$ to $V_0$: (S4). If $s^{(q)}=s$, then $\log M^*_k\ge\frac34\gamma n_k\ge\frac\gamma2\bar n_k$, so the $k$-th term of $V_l$ is at most $C_\lambda\exp\{c_2\bar n_k-\frac\gamma2(t_{k-1}-t_l)\}$. With $\eps_k=\sup_{i\ge k}\bar n_i/t_{i-1}\to0$ ($k\ge2$), the terms with $t_{k-1}\ge3t_l$ are at most $C_\lambda e^{-\gamma t_{k-1}/4}$ for large $l$, and sum to $O(1)$ since $t_{k-1}\ge k-1$; and the at most $3t_l$ others are at most $C_\lambda e^{3c_2\eps_lt_l}$. Hence $V_l\le e^{o(t_l)}$.
\end{proof}

From now on fix an admissible schedule for $s$. A ray $(w_k)$ of the embedded tree ($w_k\in\cT^*_k$, $w_{k+1}$ a child of $w_k$) determines a ray $\bu$ of the genealogical tree; let $\partial\cT^*$ be the compact space of such rays.

\begin{lem}[Speed and endpoints]\label{lem:lb:speed}
$D_k=st_k-o(t_k)$ and $U_k=st_k+o(t_k)$. For every ray $(w_k)$ of the embedded tree, the ray $\bu$ has speed $s$, and $\Phi(\bu)$ satisfies $(Y_{w_k}|\Phi(\bu))\ge|Y_{w_k}|-C_1$ and $D_k\le|Y_{w_k}|\le U_k$. The map $\Phi:\partial\cT^*\to\dG$ is continuous, and $K^*:=\Phi(\partial\cT^*)$ is a compact subset of $\Lambda_s$.
\end{lem}

\begin{proof}
By (S1), (S2), $\sum_{i\le k}s_in_i=s\sum_{i\le k}n_i+o(t_k)$, $\sum_{i\le k}\theta_in_i=o(t_k)$ and $k=o(t_k)$, which gives the first claim. Lemma~\ref{lem:lb:concat} applies to the increments along $\bu$ with $\bar q_k=Y_{w_k}$; for $t_k\le t<t_{k+1}$, $||Y_{u_t}|-|\bar q_k||\le r_\mu\bar n_{k+1}=o(t_k)$, so $|Y_{u_t}|/t\to s$, and $Y_{u_t}\to\eta$, the limit of $(\bar q_k)$. Two rays through $w\in\cT^*_k$ have endpoints with Gromov product at least $D_k-C_1-\Delta'\to\infty$, which gives continuity.
\end{proof}

\subsection{Dimension of the branching measure}\label{sec:lb:dim}

Assume now that the schedule is strongly admissible. By Lemma~\ref{lem:lb:L2} there is almost surely a finite Borel measure $\nu^*$ on $\partial\cT^*$ with $\nu^*\{\text{rays through }w\}=\Pi_k^{-1}W^*_w$ for $w\in\cT^*_k$, of mass $W^*$. For $w\in\cT^*_j$ let $\nu^*_w$ be the measure on rays through $w$ with $\nu^*_w\{\text{rays through }v\}=\Pi_{(j,k]}^{-1}W^*_v$ ($v\in\cT^*_k$, $v\succeq w$), so that $\nu^*$ restricted to rays through $w$ is $\Pi_j^{-1}\nu^*_w$. Let $L_k=\lfloor D_k\rfloor$ and $r_k=C_a^{-1}a^{-L_k}$, so that $d_a(\xi,\eta)\le r_k$ implies $(\xi|\eta)\ge L_k$.

\begin{prop}[Two-point estimate]\label{prop:lb:twopoint}
$\EE\,(\nu^*\otimes\nu^*)\{(\bu,\bu'):(\Phi\bu|\Phi\bu')\ge L_k\}\le e^{o(t_k)}\,\Pi_k^{-1}$ as $k\to\infty$.
\end{prop}

\begin{proof}
\emph{The level $l^*$.} For large $k$ let $l^*=\max\{l\ge0:U_l\le L_k\}$; since $U_k>D_k\ge L_k$, $l^*<k$. Put $E_k=\max_{l\le k}|U_l-st_l|$; then $E_k=o(t_k)$ (split $l\le l_0$, where $|U_l-st_l|\le c(l_0)$, and $l>l_0$, where $|U_l-st_l|\le\eps t_l\le\eps t_k$ by Lemma~\ref{lem:lb:speed}). By maximality, $st_k-o(t_k)\le L_k<U_{l^*+1}\le st_{l^*}+s\bar n_k+E_k$, using that $n$ is nondecreasing; as $\bar n_k=o(t_k)$ and $s>0$, $t_k-t_{l^*}=o(t_k)$; in particular $l^*\to\infty$, and $D_{l^*}\ge0$ for large $k$, as needed in Lemma~\ref{lem:lb:count}. Therefore
\begin{equation}\label{eq:lb:lstar}
\Pi_k/\Pi_{l^*}=\prod_{l^*<i\le k}M^*_i\le\lambda^{t_k-t_{l^*}}=e^{o(t_k)}.
\end{equation}

\emph{Decomposition.} A pair of rays either agrees up to generation $l^*$, or has a last common vertex $w\in\cT^*_j$, $j<l^*$, and passes through distinct children $v\ne v'$ of $w$. Hence the quantity to be estimated is at most $\EE\,\mathrm{(I)}+\sum_{j<l^*}\EE\,\mathrm{(II)}_j$, where
\[
\mathrm{(I)}=\sum_{w\in\cT^*_{l^*}}\Pi_{l^*}^{-2}(W^*_w)^2,\qquad\mathrm{(II)}_j=\sum_{w\in\cT^*_j}\sum_{v\ne v'}\Pi_{j+1}^{-2}(\nu^*_v\otimes\nu^*_{v'})\{(\Phi\bu|\Phi\bu')\ge L_k\},
\]
the inner sum over ordered pairs of distinct children of $w$. By Lemma~\ref{lem:lb:L2}, $\EE\,\mathrm{(I)}\le\Pi_{l^*}^{-1}(1+V_{l^*})\le e^{o(t_k)}\Pi_k^{-1}$, using \eqref{eq:lb:lstar}.

\emph{The terms $\mathrm{(II)}_j$.} Fix $w$, $v\ne v'$ and $\xi\in\dG$. If a ray $\bu'$ through $v'$ satisfies $(\Phi\bu'|\xi)\ge L_k$, let $z=Y_{w'}$ for its vertex $w'\in\cT^*_{l^*}$. By Lemma~\ref{lem:lb:speed}, $(z|\Phi\bu')\ge|z|-C_1$ and $D_{l^*}\le|z|\le U_{l^*}\le L_k$, so $(z|\xi)\ge\min\{|z|-C_1,L_k\}-\Delta'=|z|-C_2$ with $C_2=C_1+\Delta'$. So $z$ lies in $Z(\xi)=\{z:D_{l^*}\le|z|\le U_{l^*},\ (z|\xi)\ge|z|-C_2\}$, which has at most $\beta_{C_2}(U_{l^*}-D_{l^*}+1)\le Ct_k$ elements by Lemma~\ref{lem:lb:count}. Hence $\nu^*_{v'}\{(\Phi\bu'|\xi)\ge L_k\}\le\Pi_{(j+1,l^*]}^{-1}\sum_{w'\in\cT^*_{l^*},w'\succeq v'}W^*_{w'}\mathbf 1\{Y_{w'}\in Z(\xi)\}$. Let $\mathsf h(\xi)$ be the conditional expectation of the left side given $\cF_{t_{j+1}}$, computed under the law $\mathsf Q_{Y_{v'}}$ of the subtree of $v'$, which is the law of a branching random walk translated by $Y_{v'}$, with the schedule shifted by $j+1$; this defines $\mathsf h$ for every $\xi$ and as a Borel function of $\xi$. Indeed, the cylinder masses of $\nu^*_{v'}$ are measurable martingale limits, the endpoint map is a limit of measurable position maps, and the set $\{(\eta,\xi):(\eta|\xi)\ge L\}$ is closed (with the convention above, $(\cdot|\cdot)$ is upper semicontinuous on $\dG\times\dG$, by diagonal approximation), so the integrand is jointly measurable. Conditioning first on $\cF_{t_{l^*}}$ and using $\EE[W^*_{w'}\mid\cF_{t_{l^*}}]=1$ and Lemma~\ref{lem:lb:branching}(c),
\begin{equation}\label{eq:lb:h}
\mathsf h(\xi)\le\Pi_{(j+1,l^*]}^{-1}(\lambda\rho)^{t_{l^*}-t_{j+1}}\,\#Z(\xi)\le Ct_k\,\Pi_{j+1}/\Pi_{l^*}.
\end{equation}
Given $\cF_{t_{j+1}}$, the subtrees of $v$ and $v'$ are independent (also if $Y_v=Y_{v'}$), so by Fubini the conditional expectation of $(\nu^*_v\otimes\nu^*_{v'})\{\cdots\}$ is that of $\int\mathsf h(\Phi\bu)\,\nu^*_v(d\bu)$, which is at most $Ct_k\Pi_{j+1}/\Pi_{l^*}$. The expected number of ordered pairs $(v,v')$ is $\Pi_j\EE[\mathfrak X^{(j+1)}(\mathfrak X^{(j+1)}-1)]\le\Pi_jC_\lambda\lambda^{2\bar n_{j+1}}$, so
\[
\EE\,\mathrm{(II)}_j\le\frac{CC_\lambda t_k\lambda^{2\bar n_{j+1}}}{M^*_{j+1}\Pi_{l^*}}=CC_\lambda t_k\,\frac{\lambda^{\bar n_{j+1}}}{\varpi_{j+1}}\cdot\frac{\Pi_k}{\Pi_{l^*}}\cdot\frac1{\Pi_k}\le e^{o(t_k)}\Pi_k^{-1},
\]
because $\lambda^{\bar n_{j+1}}/\varpi_{j+1}\le e^{c_2\bar n_k}=e^{o(t_k)}$ by (S3), (S2), and by \eqref{eq:lb:lstar}. There are fewer than $k\le t_k$ values of $j$.
\end{proof}

Here the sum over split generations has at most $k$ terms and each uses $P^n(x,y)\le\rho^n$ at one time only; this is why $\lambda=R$ is allowed without a local limit theorem.

\begin{prop}[Local dimension]\label{prop:lb:localdim}
Let $\hat\nu=\Phi_*\nu^*$. Almost surely, for $\hat\nu$-a.e.\ $\xi$,
\[
\liminf_{r\to0}\frac{\log\hat\nu(B(\xi,r))}{\log r}\ge\frac{f(s)}{\log a}.
\]
\end{prop}

\begin{proof}
Fix a rational $\eps\in(0,\log\lambda-I(s))$. Let $F_k=\{\xi:\hat\nu(B(\xi,r_k))>e^{\eps t_k}\Pi_k^{-1}\}$, a Borel set, since $\xi\mapsto\hat\nu(B(\xi,r))$ is upper semicontinuous for closed balls. By Markov's inequality and Proposition~\ref{prop:lb:twopoint}, $\EE\hat\nu(F_k)\le e^{-\eps t_k}\Pi_k\EE\int\hat\nu(B(\xi,r_k))\,\hat\nu(d\xi)\le e^{-\eps t_k+o(t_k)}$, which is summable; so $\EE\sum_k\hat\nu(F_k)<\infty$ and $\hat\nu(\limsup_kF_k)=0$ almost surely. By (S3), $\log\Pi_k\ge t_k(\log\lambda-I(s))-o(t_k)$, so the numerator below is positive for large $k$. The radii $r_k$ decrease to $0$ since $D_{k+1}-D_k\to\infty$. For $\xi\notin\limsup F_k$ and $r_{k+1}\le r\le r_k$ with $k$ large,
\[
\frac{\log\hat\nu(B(\xi,r))}{\log r}\ge\frac{\log\Pi_k-\eps t_k}{L_{k+1}\log a+\log C_a},
\]
and $L_{k+1}\le U_{k+1}=st_k+o(t_k)$ by (S2). Hence the $\liminf$ is at least $(\log\lambda-I(s)-\eps)/(s\log a)$; let $\eps\downarrow0$.
\end{proof}

We use the mass distribution principle \cite[Principle~4.2]{falconer_fractal_2003} in the following local form. \emph{Let $\varkappa$ be a finite Borel measure on a metric space, $K$ a Borel set with $\varkappa(K)>0$, and $D>0$ with $\liminf_{r\to0}\log\varkappa(B(\xi,r))/\log r\ge D$ for $\varkappa$-a.e.\ $\xi\in K$; then $\dimH K\ge D$.} Proof: let $0<D'<D$. The sets $K_m=\{\xi\in K:\varkappa(B(\xi,r))\le r^{D'}\text{ for all rational }r<1/m\}$ are Borel (upper semicontinuity of $\xi\mapsto\varkappa(B(\xi,r))$; balls are closed, as in Lemma~\ref{lem:cube}), and for $\xi\in K_m$ the bound $\varkappa(B(\xi,r))\le r^{D'}$ then holds for all real $r<1/m$, since $B(\xi,r)=\bigcap_{r'\downarrow r}B(\xi,r')$ over rationals $r'$; the $K_m$ increase to a set of full measure in $K$; so $\varkappa(K_m)>0$ for some $m$. If sets $U_i$ of diameter $<1/m$ cover $K_m$ and $\xi_i\in U_i\cap K_m$, then $U_i\subseteq B(\xi_i,\operatorname{diam}U_i)$, so $\sum_i(\operatorname{diam}U_i)^{D'}\ge\sum_i\varkappa(B(\xi_i,\operatorname{diam}U_i))\ge\varkappa(K_m)>0$ (a set of diameter $0$ meeting $K_m$ is a point of mass $0$). Hence $\mathcal H^{D'}(K)>0$.

\subsection{Proof of Theorem~\ref{thm:spectrum}(2)}\label{sec:lb:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:spectrum}(2)]
The upper bound is part (1). Fix an admissible schedule, strongly admissible if $I(s)<\log\lambda$ (Lemma~\ref{lem:lb:schedule}). By Lemma~\ref{lem:lb:L2}, $q^*:=\PP(W^*>0)>0$; on $\{W^*>0\}$ every $\cT^*_k$ is non-empty, so by K\"onig's lemma (each vertex has finitely many children) $\partial\cT^*\ne\emptyset$, and $\emptyset\ne K^*\subseteq\Lambda_s$ (Lemma~\ref{lem:lb:speed}). If $I(s)<\log\lambda$, then on $\{W^*>0\}$ the measure $\Phi_*\nu^*$ has mass $W^*>0$ and lies on $K^*$, so $\dimH\Lambda_s\ge\dimH K^*\ge f(s)/\log a$ by Proposition~\ref{prop:lb:localdim} and the mass distribution principle. If $I(s)=\log\lambda$, then $f(s)=0$, and $\dimH\Lambda_s=0=f(s)/\log a$ because $\Lambda_s\neq\emptyset$ and part (1) gives the upper bound.

Zero--one argument: for a particle $u$ of generation $t$, run the construction in the subtree of $u$, with positions $Y_u^{-1}Y_{u'}$ and generations counted from $t$, and let $W^*_{(u)}$, $K^*_{(u)}$ be the resulting objects. Given $\cF_t$ the events $\{W^*_{(u)}>0\}$, $|u|=t$, are independent with probability $q^*$, so the probability that none occurs is $\EE(1-q^*)^{Z_t}\to0$, as $Z_t\to\infty$ ($p_0=0$, $\lambda>1$). A ray of the subtree of $u$ with relative speed $s$ is a ray of speed $s$, since $||Y_uy|-|y||\le|Y_u|$, and its endpoint is $Y_u$ times the relative endpoint; so $Y_uK^*_{(u)}\subseteq\Lambda_s$. Left multiplication by $Y_u$ is bi-Lipschitz on $(\dG,d_a)$ (Section~\ref{sec:lb:geom}); so $\dimH Y_uK^*_{(u)}=\dimH K^*_{(u)}$. As there are countably many particles, the conclusions hold almost surely for every $u$ with $W^*_{(u)}>0$.
\end{proof}

\begin{remark}[Where the hypotheses enter]\label{rem:lb:hyp}
Symmetry and $\lambda\le R$ are used only through $\lambda^nP^n(x,y)\le(\lambda\rho)^n\le1$ in \eqref{eq:lb:h}; symmetry is also used, inessentially, to realise the elements $\sigma_i$ in a common number $m_0$ of steps. The large deviation lower bound, the alignment and the embedded process need neither. Symmetry cannot simply be dropped. On $\FF_2=\langle u,v\rangle$ let $\mu(u)=0.97$, $\mu(u^{-1})=\mu(v)=\mu(v^{-1})=0.01$, and let every particle have $4$ children. With the homomorphism $\chi(u)=1$, $\chi(v)=0$, $P^n(e,e)\le\inf_{\vartheta>0}\EE e^{-\vartheta\chi(S_n)}=(0.02+2\sqrt{0.0097})^n<4^{-n}$, so $\lambda<R$. But $\PP(S_n=u^n)\ge0.97^n$ gives $I(1)\le-\log0.97$, so $f(1)\ge\log3.88>\log3$, and $f(1)/\log3$ exceeds $\dimH\partial\FF_2=1$ for $a=3$. The proof breaks exactly at \eqref{eq:lb:h}, since $\lambda^nP^n(e,u^n)\ge3.88^n$.
\end{remark}

\section{The limit set: proof of Corollary~\ref{cor:limitset}}\label{sec:ls}

The lower bound in Corollary~\ref{cor:limitset} comes from Theorem~\ref{thm:spectrum}(2). For the upper bound (Proposition~\ref{prop:ls:upper}) we cover $\Lambda$ by shadows of last exits of ancestral paths from balls (Lemma~\ref{lem:ls:lastexit}). Throughout this section $\mu$ is symmetric. Put $M_R=G_R(e,e)<\infty$ (Section~\ref{sec:prelim:rw}) and $\mathbb B_m=\{x:|x|\le m\}$; extend $\Sigma_n(z)=\sum_{|x|=n}G_z(e,x)$ (Section~\ref{sec:proof3:omega}) to $z=R$, and let $\tilde\omega(z)=\limsup_n\frac1n\log\Sigma_n(z)$, so $\tilde\omega=\omega$ on $(0,R)$. A \emph{$\mu$-path} is a sequence $(v_0,\dots,v_t)$, $t\ge0$, with $v_{i-1}^{-1}v_i\in\supp\mu$; for $0<r\le R$, $\mathscr G^r_{x,z}$ is the measure on $\mu$-paths from $x$ to $z$ giving $(v_0,\dots,v_t)$ the mass $r^t\prod_i\mu(v_{i-1}^{-1}v_i)$, of total mass $G_r(x,z)$. The \emph{ancestral path} of a particle $u$ of generation $t$ is $(Y_{u_0},\dots,Y_{u_t})$, $u_i$ its ancestor in generation $i$. Summing the many-to-one formula of the proof of Lemma~\ref{lem:lb:branching}(b) over generations, for every set $\mathsf P$ of $\mu$-paths from $e$ to $z$ and $\lambda\le R$, the expected number of particles $u$ with $Y_u=z$ whose ancestral path lies in $\mathsf P$ is $\mathscr G^\lambda_{e,z}(\mathsf P)$, and, path by path since $\lambda^t\le R^t$,
\begin{equation}\label{eq:ls:m21}
\mathscr G^\lambda_{e,z}(\mathsf P)\le\mathscr G^R_{e,z}(\mathsf P).
\end{equation}

\subsection{The Green function on spheres}\label{sec:ls:green}

Let $0<r\le R$. If $F_r(x,y)$ is the $\mathscr G^r_{x,y}$-mass of the paths that visit $y$ only at the end (so $F_r(y,y)=1$, from the path of length $0$), then $G_r(x,y)=F_r(x,y)G_r(y,y)$ and $F_r(x,y)G_r(y,z)\le G_r(x,z)$ (split at the first visit to $y$; concatenate), so, as in \cite[(2.4)]{gouezel_local_2014}, and by symmetry for $z=x$,
\begin{equation}\label{eq:ls:harnack}
G_r(x,y)G_r(y,z)\le M_RG_r(x,z),\qquad G_r(x,y)\le M_R\qquad(x,y,z\in\Gamma).
\end{equation}

\needspace{8\baselineskip}
\begin{prop}\label{prop:ls:super}
For $p\in\{1,2\}$, $r\in[1,R]$ and $n\ge0$ let $U_p(r,n)=\sum_{|x|=n}G_r(e,x)^p$. There are $B_1,B_2$ such that $U_p(r,m)U_p(r,n)\le B_pU_p(r,m+n)$ for all such $p,r$ and all $m,n\ge0$. Consequently: (a) for $r\in[1,R]$, $\tilde\omega(r)=\lim_n\frac1n\log\Sigma_n(r)\ge0$ and $\Sigma_n(r)\le B_1e^{n\tilde\omega(r)}$ for all $n$; (b) $\tilde\omega(R)=\omega(R)$; (c) $\sum_{|x|=n}G_R(e,x)^2\le B_2$ for all $n$.
\end{prop}

Supermultiplicativity for $p=1$ and (a), (b) are due to Dussaule, Wang and Yang \cite[Lemma~3.2, Cor.~3.4]{dussaule_branching_2025}, and (c) is Gou\"ezel's \cite[Lemma~2.5]{gouezel_local_2014} (stated for $G_R(e,x)G_R(x,e)=G_R(e,x)^2$; numbering of arXiv:2211.07213v1, 1209.3217v1); we follow their proofs.

\begin{proof}
\emph{Shift.} If $d(x,y)=1$ and $r\ge1$, then $G_r(x,y)\ge c_G:=\min_{s\in\cS}G_1(e,s)>0$ (admissibility), so $G_r(e,x)\le(M_R/c_G)G_r(e,y)$ by \eqref{eq:ls:harnack}. Choosing for $|x|=N+1$ a neighbour $y$ with $|y|=N$ (each $y$ is chosen at most $\#\cS$ times) gives $U_p(r,N+1)\le C_pU_p(r,N)$, $C_p=\#\cS(M_R/c_G)^p\ge1$.

\emph{Extension.} Take $\sigma_i$, $m_0$, $c_S$, $|\sigma|_{\max}$ as in Section~\ref{sec:lb:blocks} (there $L>2C_S+3\Delta'$), and put $\beta_S=\#\mathbb B_{2C_S+6\Delta'}$. For $|g|=m$, $|\hat g|=n$, Lemma~\ref{lem:lb:schottky}(b) with $y=g^{-1}$ and $y=\hat g$ yields a smallest $i$ with $(g^{-1}|\sigma_i)\le C_S$ and $(\hat g|\sigma_i^{-1})\le C_S$; let $\Psi(g,\hat g)=g\sigma_i\hat g$. The chain $e,g,g\sigma_i,g\sigma_i\hat g$ has corner products $(g^{-1}|\sigma_i),(\sigma_i^{-1}|\hat g)\le C_S$ and middle segment $|\sigma_i|>2C_S+3\Delta'$, so Lemma~\ref{lem:lb:chain}(ii) gives $m+n\le|\Psi(g,\hat g)|\le m+n+|\sigma|_{\max}$, and (iii) with $k=1$ gives $(g|z)=m-(e|z)_g\ge m-C_S-2\Delta'$ for $z=\Psi(g,\hat g)$. If also $z=\Psi(g',\hat g')$, $|g'|=m$, then $(g|g')\ge m-C_S-3\Delta'$, so $d(g,g')\le2C_S+6\Delta'$; as $g,i$ determine $\hat g$, $z$ has at most $3\beta_S$ preimages.

\emph{Supermultiplicativity.} For $r\ge1$, $G_r(e,\sigma_i)\ge\mu^{*m_0}(\sigma_i)\ge c_S$, so by \eqref{eq:ls:harnack} twice, $G_r(e,g\sigma_i\hat g)\ge M_R^{-2}G_r(e,g)G_r(g,g\sigma_i)G_r(g\sigma_i,g\sigma_i\hat g)\ge c_SM_R^{-2}G_r(e,g)G_r(e,\hat g)$. Raising to the power $p$ and summing, with the multiplicity and shift bounds, $U_p(r,m)U_p(r,n)\le3\beta_S(M_R^2/c_S)^p\sum_{j=0}^{|\sigma|_{\max}}U_p(r,m+n+j)\le B_pU_p(r,m+n)$ with $B_p=3\beta_S(M_R^2/c_S)^p(|\sigma|_{\max}+1)C_p^{|\sigma|_{\max}}$. All $U_p(r,n)$ are positive and finite (admissibility, \eqref{eq:ls:harnack}).

(a) By Fekete's lemma for the superadditive sequence $\log(\Sigma_n(r)/B_1)$, $\tilde\omega(r)=\lim_n\frac1n\log\Sigma_n(r)=\sup_{n\ge1}\frac1n\log(\Sigma_n(r)/B_1)$, and $m=n=0$ gives $\Sigma_0(r)\le B_1$. As $\sum_n\Sigma_n(r)=\sum_tr^t=\infty$, $\tilde\omega(r)\ge0$. (b) For $n\ge1$ and $1\le r<R$, (a) gives $\frac1n\log(\Sigma_n(r)/B_1)\le\omega(r)\le\omega(R)$ ($\omega$ is increasing, Lemma~\ref{lem:omega}). As $\Sigma_n(r)\uparrow\Sigma_n(R)$ for $r\uparrow R$ (monotone convergence), taking the supremum over $n$ gives $\tilde\omega(R)\le\omega(R)$; conversely $\omega(r)\le\tilde\omega(R)$ for $r<R$, as $G_r\le G_R$. (c) For $1\le r<R$, $G_r(e,\cdot)=\sum_kr^kP^k\delta_e\in\ell^2(\Gamma)$ as $\|rP\|=r\rho<1$ (Section~\ref{sec:prelim:rw}), so $U_2(r,n)\to0$ and $D_r=\sup_nU_2(r,n)$ is attained at some $n^*$; then $D_r^2\le B_2U_2(r,2n^*)\le B_2D_r$, so $D_r\le B_2$. Let $r\uparrow R$.
\end{proof}

\subsection{Occupation of balls}\label{sec:ls:occ}

If geodesic triangles in the Cayley graph are $\delta_s$-slim, every geodesic triangle has a vertex within $D_0=\delta_s+2$ of the vertex sets of all three sides (the points of the third side $\delta_s$-close to the first, resp.\ second, side form two closed sets covering it, each containing an endpoint; they meet). For each $g\in\Gamma$ fix a geodesic edge path $[e,g]$ from $e$ to $g$, so that $x[e,g]$ is a geodesic from $x$ to $xg$; at most $\beta_0(|g|+1)$ vertices lie within $D_0$ of it, $\beta_0=\#\mathbb B_{D_0}$.

\begin{lem}\label{lem:ls:ballnorm}
The operator $\mathsf K_m$ on $\ell^2(\mathbb B_m)$ with kernel $G_R(u,v)$, $u,v\in\mathbb B_m$, has norm $\|\mathsf K_m\|\le C_K(m+1)^2$, $C_K=2\beta_0^{3/2}B_2^{1/2}$.
\end{lem}

\begin{proof}
It suffices to bound $\langle \varphi,\mathsf K_m\chi\rangle$ for $\varphi,\chi\ge0$ supported in $\mathbb B_m$. Let $\kappa(g)=G_R(e,g)\mathbf 1\{|g|\le2m\}$. For $u,v\in\mathbb B_m$ choose a vertex $o$ within $D_0$ of the sides $[e,u]$, $[e,v]$ and $u[e,u^{-1}v]$ of a geodesic triangle, and put $b=o^{-1}u$, $c=o^{-1}v$. Let $\mathsf H(o,b)=\varphi(ob)\mathbf 1\{d(o,[e,ob])\le D_0\}$, $\mathsf F(o,c)=\chi(oc)\mathbf 1\{d(o,[e,oc])\le D_0\}$ and $\mathsf J(b,c)=\kappa(b^{-1}c)\mathbf 1\{d(b^{-1},[e,b^{-1}c])\le D_0\}$. Since $b^{-1}c=u^{-1}v$ and $d(b^{-1},[e,u^{-1}v])=d(o,u[e,u^{-1}v])\le D_0$, we have $\varphi(u)G_R(u,v)\chi(v)=\mathsf H(o,b)\mathsf J(b,c)\mathsf F(o,c)$, and $(u,v)\mapsto(o,b,c)$ is injective. Hence, by Cauchy--Schwarz for Hilbert--Schmidt norms, $\langle \varphi,\mathsf K_m\chi\rangle\le\sum_{o,b,c}\mathsf H(o,b)\mathsf J(b,c)\mathsf F(o,c)\le\|\mathsf H\|_{\rm HS}\|\mathsf J\|_{\rm HS}\|\mathsf F\|_{\rm HS}$. Here $\|\mathsf H\|_{\rm HS}^2=\sum_u\varphi(u)^2\#\{o:d(o,[e,u])\le D_0\}\le\beta_0(m+1)\|\varphi\|_2^2$, likewise for $\mathsf F$, and by Proposition~\ref{prop:ls:super}(c), $\|\mathsf J\|_{\rm HS}^2=\sum_g\kappa(g)^2\#\{b:d(b^{-1},[e,g])\le D_0\}\le\beta_0(2m+1)\sum_{n\le2m}U_2(R,n)\le\beta_0(2m+1)^2B_2$.
\end{proof}

For a $\mu$-path $\gamma=(v_0,\dots,v_t)$ let $N_m(\gamma)=\#\{i\le t:v_i\in\mathbb B_m\}$.

\begin{lem}\label{lem:ls:occupation}
There is $C_O$ such that $\mathscr G^R_{x,z}\{N_m\ge T\}\le C_O\exp(C_Om-T/(C_O(m+1)^2))$ for all $x,z\in\Gamma$ and $m,T\ge0$.
\end{lem}

\begin{proof}
Let $j\ge1$. Cutting a path at $j$ marked visit times to $\mathbb B_m$ is injective and the weight factorises, so with $\alpha(v)=G_R(x,v)\mathbf 1_{\mathbb B_m}(v)$, $\alpha'(v)=G_R(v,z)\mathbf 1_{\mathbb B_m}(v)$ and \eqref{eq:ls:harnack},
\[
\int\tbinom{N_m}{j}d\mathscr G^R_{x,z}\le\sum_{v_1,\dots,v_j\in\mathbb B_m}G_R(x,v_1)\prod_{l<j}G_R(v_l,v_{l+1})G_R(v_j,z)=\langle\alpha,\mathsf K_m^{j-1}\alpha'\rangle\le M_R^2\,\#\mathbb B_m\|\mathsf K_m\|^{j-1}.
\]
With $\varsigma=(2C_K(m+1)^2)^{-1}\le1$ (as $\beta_0,B_2\ge1$), $\varsigma\|\mathsf K_m\|\le\frac12$ by Lemma~\ref{lem:ls:ballnorm}, so $\int(1+\varsigma)^{N_m}d\mathscr G^R_{x,z}=\sum_j\varsigma^j\int\binom{N_m}{j}d\mathscr G^R_{x,z}\le M_R+2\varsigma M_R^2\#\mathbb B_m$. Conclude by Markov's inequality, $\#\mathbb B_m\le(\#\cS)^{m+1}$ and $\log(1+\varsigma)\ge\varsigma/2$.
\end{proof}

\subsection{The upper bound}\label{sec:ls:upper}

\begin{lem}[cf.\ {\cite[III.H.3.21]{bridson_metric_1999}}]\label{lem:ls:chain}
Let $\mathsf b=\log2/(2\Delta')$, $q(x,y)=e^{-\mathsf b(x|y)}$ for $x\ne y$ and $q(x,x)=0$. Then $q(v_0,v_t)\le2\sum_{i<t}q(v_i,v_{i+1})$ for all $v_0,\dots,v_t\in\Gamma$.
\end{lem}

\begin{proof}
By the four-point inequality, $q(x,z)\le\sqrt2\max\{q(x,y),q(y,z)\}$. Induct on $t$; the cases $t\le1$ and $S:=\sum_{i<t}q(v_i,v_{i+1})=0$ are clear. Otherwise let $p$ be the largest index with $\sum_{i<p}q(v_i,v_{i+1})\le S/2$; then $p<t$ and $\sum_{p<i<t}q(v_i,v_{i+1})\le S/2$, so by induction $q(v_0,v_p),q(v_{p+1},v_t)\le S$; also $q(v_p,v_{p+1})\le S$. Hence $q(v_0,v_t)\le\sqrt2\max\{q(v_0,v_p),\sqrt2\max\{q(v_p,v_{p+1}),q(v_{p+1},v_t)\}\}\le2S$.
\end{proof}

\begin{lem}[Last exits]\label{lem:ls:lastexit}
Let $\lambda\le R$. There are deterministic $D_V,C_L$ such that almost surely, for all large $m$, the ancestral path of every particle visits $\mathbb B_m$ fewer than $D_V(m+1)^3$ times, and there is a (random) $k_0$ such that for every $k\ge k_0$ and every particle $u$ with $|Y_u|>k$, the last point $w$ of its ancestral path in $\mathbb B_k$ is a visited site with $k-r_\mu<|w|\le k$ and $(w|Y_u)\ge k-C_L\log(k+1)$.
\end{lem}

\begin{proof}
Let $t_m=\lceil D_V(m+1)^3\rceil$. If some ancestral path visits $\mathbb B_m$ at least $t_m$ times, the particle $u$ on it at the $t_m$-th visit has $Y_u\in\mathbb B_m$ and $N_m\ge t_m$ along its own ancestral path. By \eqref{eq:ls:m21} and Lemma~\ref{lem:ls:occupation}, the expected number of such $u$ is at most $\sum_{z\in\mathbb B_m}\mathscr G^R_{e,z}\{N_m\ge t_m\}\le(\#\cS)^{m+1}C_O\exp(C_Om-D_V(m+1)/C_O)$, summable in $m$ if $D_V>C_O(C_O+\log\#\cS)$; Borel--Cantelli gives the first claim, for $m\ge k_0$ say, with $k_0$ random.

Now let $k\ge k_0$, $u$ and $w$ as stated. The point $w$ is the position of an ancestor of $u$, and the next point of the ancestral path has norm $>k$, so $|w|>k-r_\mu$. Let $w=v_{i_0},\dots,v_t=Y_u$ be the rest of the ancestral path; then $|v_i|>k$ for $i>i_0$, $(v_i|v_{i+1})\ge|v_i|-r_\mu$, and $\#\{i>i_0:|v_i|=m\}\le D_V(m+1)^3$ for $m>k$. As $w\ne Y_u$, Lemma~\ref{lem:ls:chain} gives $e^{-\mathsf b(w|Y_u)}\le2e^{\mathsf br_\mu}(e^{-\mathsf b(k-r_\mu)}+D_V\sum_{m>k}(m+1)^3e^{-\mathsf bm})\le C(k+1)^3e^{-\mathsf bk}$; take logarithms. This gives the claim with $C_L$ depending only on $\mathsf b$, $r_\mu$ and $D_V$, and we enlarge $k_0$ so that $k-C_L\log(k+1)-\Delta'\ge0$ for $k\ge k_0$.
\end{proof}

\begin{prop}[Upper bound]\label{prop:ls:upper}
If $\mu$ is symmetric and $1<\lambda\le R$, then almost surely $\dimH\Lambda\le\omega(\lambda)/\log a$.
\end{prop}

\begin{proof}
Let $\mathcal V_m$ be the set of visited sites $x$ with $|x|=m$. By \eqref{eq:ls:m21} and Proposition~\ref{prop:ls:super}(a), $\EE\#\mathcal V_m\le\Sigma_m(\lambda)\le B_1e^{m\tilde\omega(\lambda)}$ (as in \cite[Prop.~4.2]{dussaule_branching_2025}), so almost surely $\#\mathcal V_m\le e^{m(\tilde\omega(\lambda)+\eta)}$ for all rational $\eta>0$ and $m\ge m_\eta$. Work on this event and that of Lemma~\ref{lem:ls:lastexit}. Let $\xi\in\Lambda$ and $k\ge k_0$. There is a particle $u$ with $(Y_u|\xi)\ge k+1$, hence $|Y_u|>k$ (as $(x|\eta)\le|x|$). For the last point $w$ of its ancestral path in $\mathbb B_k$, Lemma~\ref{lem:ls:lastexit} and the four-point inequality on $\bG$ (Section~\ref{sec:lb:geom}) give $(w|\xi)\ge\min\{(w|Y_u),(Y_u|\xi)\}-\Delta'\ge k-C_L\log(k+1)-\Delta'$. Hence, for every $k\ge k_0$, the shadows $U(w,k-C_L\log(k+1)-\Delta')$, $w\in\mathcal V_m$, $k-r_\mu<m\le k$, cover $\Lambda$. This is a cover by at most $r_\mu e^{k(\tilde\omega(\lambda)+\eta)}$ sets (for $k-r_\mu\ge m_\eta$, as $\tilde\omega(\lambda)\ge0$) of diameter at most $C_a'a^{\Delta'}(k+1)^{C_L\log a}a^{-k}$. For $\theta\log a>\tilde\omega(\lambda)+\eta$ the sum of the $\theta$-th powers of these diameters tends to $0$ as $k\to\infty$, so $\mathcal H^\theta(\Lambda)=0$. Let $\eta\downarrow0$; finally $\tilde\omega(\lambda)=\omega(\lambda)$, by definition for $\lambda<R$ and by Proposition~\ref{prop:ls:super}(b) for $\lambda=R$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:limitset}]
By Proposition~\ref{prop:duality}, $\sup_{s>0}f(s)=\omega(\lambda)>\omega(1)=0$; choose $s_j$ with $f(s_j)>0$, i.e.\ $I(s_j)<\log\lambda$, and $f(s_j)\to\omega(\lambda)$. By Theorem~\ref{thm:spectrum}(2), almost surely $\dimH\Lambda_{s_j}=f(s_j)/\log a$ for all $j$; as endpoints of rays of positive speed are accumulation points of $\{Y_u\}$, $\dimH\Lambda\ge\dimH\bigcup_s\Lambda_s\ge\omega(\lambda)/\log a$. Proposition~\ref{prop:ls:upper} gives the reverse inequality.
\end{proof}

\section{The gap: proof of Theorem~\ref{thm:gap}}\label{sec:proof2}

Part (2) combines Theorem~\ref{thm:measure} with $\Lambda=\dG$ (Lemma~\ref{lem:recurrent}) and the fundamental inequality $h\le\ell v$. For part (1), Theorem~\ref{thm:measure} gives $\dim\mu_\infty=f(\ell)/\log a$, and Theorem~\ref{thm:spectrum}(2) gives $\dimH\Lambda\ge\dimH\Lambda_s=f(s)/\log a$ for every fixed $s>0$ with $I(s)\le\log\lambda$. So the strict gap amounts to showing that $f$ is not maximal at $\ell$. This follows once $I$ grows at most quadratically to the left of $\ell$ (Lemma~\ref{lem:quadratic}), which we deduce from the central limit theorem by concatenating independent blocks.

\subsection{The recurrent regime}\label{sec:proof2:rec}

That the branching random walk is recurrent for $\lambda>R$ and transient for $\lambda\le R$ is due to Benjamini and Peres \cite{benjamini_markov_1994} (for $\lambda\ne R$) and Gantert and M\"uller \cite{gantert_critical_2006} (who cover both regimes for irreducible chains with constant mean offspring); see also \cite[Thm.~2.7]{sidoravicius_limit_2023}. We only need the following consequence, for which we give a self-contained proof that does not use symmetry.

\begin{lem}[Recurrence]\label{lem:recurrent}
Let $\mu$ be finitely supported and admissible, $p_0=0$ and $\lambda>R$. Then almost surely every $y\in\Gamma$ is visited by particles of infinitely many generations. Consequently $\Lambda=\dG$ almost surely.
\end{lem}

\begin{proof}
Since $\lambda\rho>1$ and $\rho=\limsup_nP^n(e,e)^{1/n}$, there is $n\ge1$ with $\mathsf m:=\lambda^nP^n(e,e)>1$. For a particle $u$, call a descendant $u'$ of $u$ an \emph{$n$-return} if $|u'|=|u|+n$ and $Y_{u'}=Y_u$, and define the \emph{embedded process of $u$}: its generation $0$ is $\{u\}$, and generation $j+1$ consists of the $n$-returns of the members of generation $j$. Given $Y_u$, the relative displacements in the subtree of $u$ are those of a branching random walk from $e$, so by translation invariance and independence the embedded process is a Galton--Watson process, whose offspring law (the number of $n$-returns of one particle) does not depend on $u$ and has mean $\lambda^nP^n(e,e)=\mathsf m>1$ by the many-to-one formula. Let $q_{\rm s}>0$ be its survival probability; on survival its generation sizes $E_j$ tend to infinity.

Fix $x,y\in\Gamma$ and consider a branching random walk started at $x$. By admissibility there is $r\ge1$ with $c:=\mu^{*r}(x^{-1}y)>0$. For a particle $w$ of the $j$-th generation of the embedded process of the root (so $Y_w=x$), let $V_w$ be the event that the line of first children of $w$, followed for $r$ generations, ends at $y$; this line performs a $\mu$-random walk, so $\PP(V_w\mid\cF_{jn})=c$, and the events $V_w$ for distinct $w$ of the same embedded generation are conditionally independent given $\cF_{jn}$, because they concern disjoint subtrees. Hence
\[
\PP_x(y\text{ is visited})\ge\PP_x\Big(\bigcup_{w}V_w\Big)=\EE_x\big[1-(1-c)^{E_j}\big]\xrightarrow[j\to\infty]{}q_{\rm s} ,
\]
by bounded convergence. So $\PP_x(y\text{ is visited})\ge q_{\rm s}$ for all $x$.

Now fix $y$ and $k\ge1$. Conditionally on $\cF_k$, the subtrees of the $Z_k$ particles of generation $k$ are independent branching random walks started at their positions, so $\PP(y\text{ is not visited in a generation}\ge k\mid\cF_k)\le(1-q_{\rm s})^{Z_k}$, hence $\PP(y\text{ is not visited in a generation}\ge k)\le\EE(1-q_{\rm s})^{Z_{k'}}$ for every $k'\ge k$. Since $p_0=0$ and $\lambda>1$, $Z_{k'}\to\infty$ almost surely; letting $k'\to\infty$ shows that, for each $k$, $y$ is almost surely visited in some generation $\ge k$, i.e.\ in infinitely many generations. As $\Gamma$ is countable, almost surely every element is visited in infinitely many generations. Every point of $\dG$ is a limit of elements of $\Gamma$, so $\Lambda=\dG$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}(2)]
By Lemma~\ref{lem:recurrent}, $\Lambda=\dG$ almost surely, and $\dimH\dG=v/\log a$ \cite{coornaert_mesures_1993}. By Theorem~\ref{thm:measure}, $\dim\mu_\infty=\min(\log\lambda,h)/(\ell\log a)$. The fundamental inequality $h\le\ell v$ \cite{guivarch_loi_1980} (proved below for completeness) shows $\min(\log\lambda,h)\le\ell v$. If $h<\ell v$, then $\min(\log\lambda,h)\le h<\ell v$ and the inequality $\dim\mu_\infty<\dimH\Lambda$ is strict. If $h=\ell v$, then $\min(\log\lambda,h)<\ell v$ if and only if $\log\lambda<h$. This proves the equivalence. If $\Gamma$ is not virtually free, then $h<\ell v$ by \cite[Thm.~1.5]{gouezel_entropy_2018} (see Remark~\ref{rem:criteria}), so the inequality is strict for every $\lambda>R$.
\end{proof}

\begin{remark}[The cited equality criteria]\label{rem:criteria}
The characterisation of $h=\ell v$ is Tanaka's theorem \cite[Thm.~1.1]{tanaka_hausdorff_2017}: for finitely supported admissible $\mu$ on a non-elementary hyperbolic group with a word metric, $h=\ell v$ if and only if $\pi$ is comparable with the Hausdorff measure $\mathcal H^{v/\log a}$ of $(\dG,d_a)$, i.e.\ has a density bounded above and below with respect to it. Gou\"ezel, Math\'eus and Maucourant \cite[Thm.~1.2]{gouezel_entropy_2018} state the same equivalence (for finitely supported admissible $\mu$ that is symmetric or, for a word distance, arbitrary) with the Patterson--Sullivan measure in place of $\mathcal H^{v/\log a}$; the two measures are comparable by Coornaert's Ahlfors regularity \cite{coornaert_mesures_1993}. For symmetric $\mu$ with an exponential moment whose Green metric is hyperbolic and quasi-isometric to the word metric (e.g.\ finitely supported symmetric $\mu$) this is part of \cite[Thm.~1.5]{blachere_harmonic_2011}. If $\Gamma$ is not virtually free, then $h<\ell v$ by Gou\"ezel, Math\'eus and Maucourant \cite[Thm.~1.5]{gouezel_entropy_2018} (word distance, superexponential moment, and the semigroup generated by $\supp\mu$ of finite index; all hold for finitely supported admissible $\mu$, symmetric or not), and the gap is strict for all $\lambda>R$.
\end{remark}

We spell out the fundamental inequality, since it is short. Fix $\eps>0$ and let $\mathcal E_n=\{|S_n|\le(\ell+\eps)n\}$, so $\PP(\mathcal E_n)\to1$. Splitting $H(\mu^{*n})$ according to $\mathbf1_{\mathcal E_n}$, $H(\mu^{*n})\le\log2+\PP(\mathcal E_n)\log\#B((\ell+\eps)n)+\PP(\mathcal E_n^c)\log\#B(r_\mu n)$, and $\frac1n\log\#B((\ell+\eps)n)\to(\ell+\eps)v$ while $\frac1n\PP(\mathcal E_n^c)\log\#B(r_\mu n)\to0$; hence $h\le(\ell+\eps)v$, and we let $\eps\downarrow0$.

\subsection{The rate function grows at most quadratically below the drift}\label{sec:proof2:quad}

\begin{lem}[Quadratic bound below the drift]\label{lem:quadratic}
Let $\mu$ be finitely supported and admissible (not necessarily symmetric). There are $C<\infty$ and $\eps_0>0$ such that
\[
I(\ell-\eps)\le C\eps^2\qquad\text{for }0<\eps\le\eps_0 .
\]
\end{lem}

\begin{proof}
\emph{Step 1: one block.} By Lemma~\ref{lem:inputs}(e), $(|S_n|-n\ell)/\sqrt n$ converges in law to a centred Gaussian $\mathcal N(0,\sigma^2)$ with $\sigma>0$. Since $(-\infty,-\sigma]$ is closed and the limit law has no atoms, $\PP(|S_n|\le n\ell-\sigma\sqrt n)\to c_{\mathcal N}:=\PP(\mathcal Z\le-1)>0$, where $\mathcal Z$ is a standard Gaussian variable. Hence there is $n_0$ such that
\[
\PP\big(|S_n|\le n\ell-\sigma\sqrt n\big)\ge p_{\mathcal N}:=c_{\mathcal N}/2\qquad\text{for all }n\ge n_0 .
\]

\emph{Step 2: many blocks.} Fix $n\ge n_0$ and $m\ge1$, and write $S_{nm}=\mathsf B_1\mathsf B_2\cdots\mathsf B_m$ with $\mathsf B_j=S_{(j-1)n}^{-1}S_{jn}$. The blocks $\mathsf B_j$ are i.i.d.\ with the law of $S_n$, because they are products of disjoint sets of increments. By the triangle inequality $|S_{nm}|\le\sum_{j=1}^m|\mathsf B_j|$. On the intersection of the independent events $\{|\mathsf B_j|\le n\ell-\sigma\sqrt n\}$, $j=1,\dots,m$, we have $|S_{nm}|\le m(n\ell-\sigma\sqrt n)=(\ell-\eps_n)nm$ with $\eps_n:=\sigma/\sqrt n$. Hence
\[
\PP\big(|S_{nm}|\le(\ell-\eps_n)nm\big)\ge p_{\mathcal N}^m .
\]

\emph{Step 3: from probabilities to $I$.} For $t\le0$ the exponential Chebyshev inequality gives $\PP(|S_{nm}|\le(\ell-\eps_n)nm)\le e^{-t(\ell-\eps_n)nm}\EE e^{t|S_{nm}|}$. Taking logarithms, dividing by $nm$ and letting $m\to\infty$ along multiples of $n$,
\[
\frac{\log p_{\mathcal N}}{n}\le\psi(t)-t(\ell-\eps_n)\qquad\text{for every }t\le0 .
\]
For $t\ge0$, $t(\ell-\eps_n)-\psi(t)\le t(\ell-\eps_n)-t\ell\le0$ by Lemma~\ref{lem:psi}. Therefore
\[
I(\ell-\eps_n)=\sup_{t\in\RR}\big(t(\ell-\eps_n)-\psi(t)\big)\le\max\Big(0,\frac{\log(1/p_{\mathcal N})}n\Big)=\frac{\log(1/p_{\mathcal N})}{\sigma^2}\,\eps_n^2 .
\]

\emph{Step 4: all small $\eps$.} Let $\eps_0=\eps_{n_0}$ and $0<\eps\le\eps_0$, and choose $n\ge n_0$ with $\eps_{n+1}<\eps\le\eps_n$. Since $I$ is nonincreasing on $[0,\ell]$ (Lemma~\ref{lem:psi}) and $\ell-\eps_n\le\ell-\eps$ (we enlarge $n_0$ if necessary so that $\eps_0<\ell$),
\[
I(\ell-\eps)\le I(\ell-\eps_n)\le\frac{\log(1/p_{\mathcal N})}{\sigma^2}\eps_n^2=\frac{\log(1/p_{\mathcal N})}{\sigma^2}\,\frac{n+1}{n}\,\eps_{n+1}^2\le\frac{2\log(1/p_{\mathcal N})}{\sigma^2}\,\eps^2 .\qedhere
\]
\end{proof}

\begin{remark}
Only the large deviation \emph{upper} bound (in its elementary Chebyshev form) enters, so Lemma~\ref{lem:quadratic} does not depend on the identification $I=\psi^*$ of \cite{boulanger_large_2023}; it does depend on the positivity of the variance in the central limit theorem, and on the uniqueness of the zero of $I$ only through $I(\ell)=0$, which is elementary. Under an exponential moment, Aoun, Mathieu and Sert obtained the second-order expansion of $I$ at $\ell$ \cite{aoun_random_2022}; for finitely supported $\mu$ it implies Lemma~\ref{lem:quadratic}. The crude bound above suffices here, and its proof is self-contained given \cite{benoist_central_2016}.
\end{remark}

\subsection{The transient regime}\label{sec:proof2:trans}

\begin{proof}[Proof of Theorem~\ref{thm:gap}(1)]
Let $\mu$ be symmetric and $1<\lambda\le R$.

\emph{The dimension of $\mu_\infty$.} For symmetric $\mu$, $\mu^{*n}(x)=P^n(e,x)\le\rho^n$, so $H(\mu^{*n})\ge n\log R$ and $h\ge\log R\ge\log\lambda$. (In fact $h\ge2\log R$, by Jensen's inequality applied to $P^{2n}(e,e)=\sum_x\mu^{*n}(x)^2\ge e^{-H(\mu^{*n})}$; so for symmetric $\mu$ the two thresholds satisfy $e^h\ge R^2$.) By Theorem~\ref{thm:measure}, $\dim\mu_\infty=\log\lambda/(\ell\log a)$ almost surely.

\emph{Strict inequality.} We have $f(\ell)=\log\lambda/\ell$. For $0<\eps\le\eps_0$, Lemma~\ref{lem:quadratic} gives
\[
f(\ell-\eps)-f(\ell)=\log\lambda\Big(\frac1{\ell-\eps}-\frac1\ell\Big)-\frac{I(\ell-\eps)}{\ell-\eps}\ge\frac{\eps}{\ell-\eps}\Big(\frac{\log\lambda}{\ell}-C\eps\Big),
\]
which is positive for $0<\eps<\min(\eps_0,\log\lambda/(C\ell))$, since $\log\lambda>0$. Fix such an $\eps$, also with $C\eps^2<\log\lambda$; then $I(\ell-\eps)\le C\eps^2<\log\lambda$ and $\ell-\eps>0$, so Theorem~\ref{thm:spectrum}(2) applies at $s=\ell-\eps$, and almost surely
\[
\dim\mu_\infty=\frac{f(\ell)}{\log a}<\frac{f(\ell-\eps)}{\log a}=\dimH\Lambda_{\ell-\eps}\le\dimH\Lambda ,
\]
since endpoints of rays of positive speed are accumulation points of $\{Y_u\}$. By Corollary~\ref{cor:limitset}, moreover $\dimH\Lambda=\omega(\lambda)/\log a=\sup_sf(s)/\log a$.\qedhere
\end{proof}

\begin{remark}\label{rem:sstar}
(a) For $1<\lambda<R$ the supremum of $f$ is attained (as $f(s)\to-\infty$ for $s\downarrow0$ because $I(0)=\log R>\log\lambda$, and $I=\infty$ beyond $r_\mu$), and every maximiser $s^*$ satisfies $s^*<\ell$: for $s\ge\ell$ one has $f(s)\le\log\lambda/s\le f(\ell)$, and $f(\ell)<f(\ell-\eps)$ by the proof above. On $\FF_2$ with simple random walk and $\lambda=1.1$, $s^*=0.304<\ell=0.5$. At $\lambda=R$ the supremum $\omega(R)$ is not attained at any $s>0$: by the square-root law $\omega(R)-\omega(z)\sim C\sqrt{R-z}$ with $C>0$, which follows from the law $e^{\omega(R)}-e^{\omega(z)}\sim C'\sqrt{R-z}$ stated in \cite[Thm.~1.1]{sidoravicius_limit_2023} for $H(z)=\limsup_n\Sigma_n(z)^{1/n}$ (symmetric $\mu$ with superexponential moment; $H(z)=e^{\omega(z)}$ for $z<R$, and $H(R)=e^{\omega(R)}$ by Proposition~\ref{prop:ls:super}(b)), for fixed $s>0$ and $z<R$ close to $R$, Proposition~\ref{prop:backbone}(a) gives $f(s)\le\omega(z)+\log(R/z)/s\le\omega(R)-\frac C2\sqrt{R-z}+\frac{R-z}{zs}<\omega(R)$. For $\lambda<R$ the rays of speed $s^*$ carry the dimension of $\Lambda$: $\dimH\Lambda_{s^*}=f(s^*)/\log a=\omega(\lambda)/\log a=\dimH\Lambda$ by Theorem~\ref{thm:spectrum}(2) and Corollary~\ref{cor:limitset}. (b) The non-strict inequality $\dim\mu_\infty\le\dimH\Lambda$ is trivial, because $\mu_\infty$ is carried by $\Lambda$. (c) For non-symmetric $\mu$ and $\lambda\le R$, Theorem~\ref{thm:measure} and Lemma~\ref{lem:quadratic} still show that $\dim\mu_\infty=\min(\log\lambda,h)/(\ell\log a)$ is strictly smaller than $\sup_sf(s)/\log a$ whenever $\log\lambda\le h$ (which is not automatic for $\lambda\le R$ without symmetry); what is missing is the identification of $\dimH\Lambda$ with $\sup_sf(s)/\log a$, which can fail without symmetry (Remark~\ref{rem:lb:hyp}).
\end{remark}

\printbibliography

\end{document}